\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{Singular values of a matrix, its permanent and the cost of sampling without replacement}
\newcommand{\TitleLines}{Singular values of a matrix, its permanent\\[.12em]and the cost of sampling without replacement}
\newcommand{\ShortTitle}{Permanents and sampling without replacement}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\newcommand{\eps}{\varepsilon}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}

\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\dd}{\,d}

\newcommand{\wh}{\widehat}
\newcommand{\calP}{\mathcal P}

\newcommand{\calN}{\mathcal N}

\newcommand{\calB}{\mathcal B}

\newcommand{\calC}{\mathcal C}

\newcommand{\calF}{\mathcal F}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\perm}{\operatorname{per}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Poi}{Poi}

\newcommand{\Gauss}{\mathcal N_{\C}}
\begin{document}
\frontmatterRMF
\begin{abstract}
We estimate the permanent of a matrix with all line sums one.
For a doubly stochastic matrix with a gap below the first singular
value, we prove McCullagh's determinant formula with relative
error $O(1/n)$ under a single third moment bound on the rescaled entries.
For regular bipartite graphs with $n$ vertices on each side and a fixed
normalized singular gap, we give a relative asymptotic formula
down to degree $C\log^6(en)$. The number of terms needed in the
exponent can grow. The determinant alone suffices for degrees
growing faster than $\sqrt n$. We compute the first correction
and show on projective planes that it changes the limit at
degree $\sqrt n$.

A polynomial change of Gaussian variables absorbs successive
terms of the logarithm, including its own Jacobian.
A separate Gaussian estimate works when singular values reach
one. For noisy sampling without replacement, we compare
relative entropy and R\'enyi divergence of order two against
independent sampling. A regularized determinant controls both.
For arbitrary lists of laws we characterize when total variation
tends to zero or to one. At the latter threshold, localization of the
eigenvectors can matter. We determine the worst order of both
divergences for Gaussian
means in every fixed dimension, Gaussian scales and Poisson means,
uniformly in the sample size and parameter range. We give a general
upper bound in terms of R\'enyi partition diameters and an example
where their harmonic sum is necessary.
\end{abstract}
\begingroup\small\linespread{.94}\selectfont
\tableofcontents
\endgroup
\section{How much is lost by sampling without replacement?}\label{sec:opening}

Suppose that each of $n$ people chooses one of $n$ places.
Their choices are independent, with respective probability rows
$A_{i\cdot}$. The chance that all places are occupied is
$\perm A=\sum_{\pi\in S_n}\prod_i A_{i,\pi(i)}$.
For uniform choices it is $n!/n^n$. If every place still expects
one person, how far can the probability move from this value?

Throughout, $P=P_n=\one\one^{\mathsf T}/n$, $n\ge2$, and
\[
 A=P+D,\qquad DP=PD=0,\qquad
 \calP(A)=\frac{n^n}{n!}\perm A .
\]
A doubly stochastic matrix is real and entrywise nonnegative, with
all row and column sums one. Some of our results only need the sum
constraints, even over $\C$. Write $s_1,\ldots,s_{n-1}$ for the
singular values of $D$ on $\one^\perp$ and set
\[
 s=\max_i s_i,\qquad F^2=\sum_i s_i^2,\qquad T=\sum_i s_i^3 .
\]
For a doubly stochastic matrix $s\le1$, by Jensen's inequality.
Our first result concerns a fixed gap $s\le1-\delta$, where
$0<\delta<1$. For $s<1$ put
\begin{equation}\label{eq:Z}
 Z_D(z)=\exp\left(\sum_{j\ge1}\frac{z^{2j}}{2j}
       \tr((D^{\mathsf T}D)^j)\right),\qquad |z|s<1.
\end{equation}
Thus $Z_D(1)=\det(I-D^{\mathsf T}D)^{-1/2}$ with the branch from
zero. For real $D$ it is $\prod_i(1-s_i^2)^{-1/2}$.

\begin{thm}[A third moment suffices]\label{th:third}
For a doubly stochastic $A$ with $s\le1-\delta$ and $F\le K$,
\[
 \frac{\calP(A)}{Z_D(1)}
     =1+O_{\delta,K}\left(\frac{F^2}{n}+\sum_{i,j}|D_{ij}|^3\right).
\]
In particular, the error is $O_{\delta,C}(1/n)$ if
$n^{-2}\sum_{i,j}|nD_{ij}|^3\le C$ and $s\le1-\delta$.
\end{thm}

This is McCullagh's determinant \cite[\S\S3--4]{McC}, since
$I-D^{\mathsf T}D=I+P-A^{\mathsf T}A$. The moment condition in
the last assertion bounds $F$ by H\"older. A complex version,
with two additional terms accounting for the row and column
norms, is proved in Section~\ref{sec:local}. Section~\ref{sec:orders}
gives an expansion to any fixed order under a finite moment hypothesis.

\subsection{Where a dimension-free error estimate has to change}

Consider a simple $d$-regular bipartite graph with $n$ vertices on
each side. Divide its biadjacency matrix by $d$ to form $A$.
Then $\calP(A)$ is the number of perfect matchings divided by
$n!(d/n)^n$. Here $F^2=n/d-1$. A bound in which the implied
constant depends on $F$ gives little information when $d=o(n)$.

\begin{thm}[The degree range]\label{th:graph}
If $s\le1-\delta$ in this graph model, then
\[
   \log\frac{\calP(A)}{Z_D(1)}=O_\delta(n/d^2)
       \qquad(d\ge C_\delta\log^6(en)).
\]
If in addition $s=o(1)$ and $d=o(n)$, then
\[
   \log\frac{\calP(A)}{Z_D(1)}
           =\left(-\frac13+o(1)\right)\frac{n}{d^2}.
\]
Here $C_\delta$ is a sufficiently large constant. In the
same degree range Theorem~\ref{th:corr} below gives a formula
with \emph{relative} error $O_\delta(1/(nd))$ by retaining
$O(\log n)$ terms and evaluating at a scalar critical point.
\end{thm}

Thus the determinant alone gives relative error $o(1)$ if
$d/\sqrt n\to\infty$. Consider the points and lines of the
projective plane over $\F_q$, with adjacency by incidence.
Here $n=q^2+q+1$, $d=q+1$ and $s=\sqrt q/(q+1)$, since
distinct points share a unique line and the unnormalized Gram
matrix is $qI+\one\one^{\mathsf T}$. The ratio in
Theorem~\ref{th:graph} tends to $e^{-1/3}$.
Replacing each vertex by $b$ copies and each edge by a complete
bipartite graph between the copies multiplies both $n$ and $d$
by $b$ and adds zero singular values after normalization.
The limit becomes $e^{-1/(3b)}$ for every fixed $b$.
Even an arbitrarily large fixed multiple of $\sqrt n$ does
not suffice for a uniform relative equivalent with the
determinant alone.

The input here is a single graph. For expected permanents in
regular ensembles see the formal expansion of Federbush
\cite[(A1)]{Fed} and the asymptotic formula of Greenhill,
Hasheminezhad, Iliffe and McKay \cite[Theorem 4.5]{GHIM}.
In the algorithmic setting Gamarnik and Katz \cite[Theorem 2]{GK}
give an approximation within a factor $(1+\eps)^n$ on bipartite
expanders, in polynomial time for fixed $\eps$, expansion and
bounded degree. We make no polynomial running time claim
for the growing expansion.

\subsection{A second experiment}

Now use the places as labels. Label $i$ carries a probability law
$P_i$ on a common measurable space. Draw $k$ different labels in
uniform random order, and observe one independent sample from each
chosen law, conditionally on the labels. Write $P_{n,k}$ for the
output law, $Q=n^{-1}\sum_i P_i$ and $Q_{n,k}=Q^{\otimes k}$.
The latter corresponds to drawing the labels with replacement.
For $f_i=dP_i/dQ$ the \emph{overlap matrix}
\begin{equation}\label{eq:channel}
               A_{ij}=\frac1n\int f_i f_j\dd Q
\end{equation}
is doubly stochastic and positive semidefinite. Squaring the
likelihood ratio gives the identity of Han and Niles-Weed
\cite[Lemma 5.1]{HNW}
\[
                  1+\chi^2(P_{n,n}\|Q_{n,n})=\calP(A).
\]
In this setting $F^2$ is the sum of the squares of the nonconstant
eigenvalues. At one end of the testing problem it determines the
answer. At the other end we need to know where the eigenvectors live.

\begin{thm}[Two testing thresholds]\label{th:testing}
Let $2\le k\le n$, $t=k/n$, $\alpha=t^2F^2$, and define
\[
        g=\min_{\substack{v\in\R^n,\ v\perp\one\\\|v\|_2=1}}
                  (1-t\,v^{\mathsf T}Dv+\|v\|_\infty^2).
\]
Put $V=\log(1+\chi^2(P_{n,k}\|Q_{n,k}))$ and
$\tau=\|P_{n,k}-Q_{n,k}\|_{\rm TV}$ with range $[0,1]$.
For any sequence of such experiments,
\begin{align*}
 \tau\to0&\quad\Longleftrightarrow\quad V\to0
                \quad\Longleftrightarrow\quad \alpha\to0,\\
 \tau\to1&\quad\Longleftrightarrow\quad V\to\infty
                \quad\Longleftrightarrow\quad \alpha+1/g\to\infty .
\end{align*}
Uniformly for $ts$ sufficiently small,
\begin{equation}\label{eq:logmarg}
 V=\frac{k(k-1)}{2(n-1)^2}F^2\,\big(1+O(ts)\big).
\end{equation}
\end{thm}

For instance, let the observation tell exactly which of two
groups contains the label, and take $k=n$. The overlap matrix has
two eigenvalues one and the rest zero, whatever the group sizes.
For a group of size $a$ the likelihood ratio is constant on the
event of exactly $a$ observations from this group, and zero off it.
The probability of the event under independent sampling is
$\binom na(a/n)^a(1-a/n)^{n-a}$. It tends to $e^{-1}$ for $a=1$
and to zero for $a=n/2$ along even $n$. The vector distinguishing
the two groups is spread out in the second example. This is the
role of the last term in $g$.

Theorem~\ref{th:testing} is proved in Sections~\ref{sec:channels}
and \ref{sec:testing}. Section~\ref{sec:entropy} shows that
the relative entropy $I_k=\KL(P_{n,k}\|Q_{n,k})$ and the
R\'enyi divergence of order two $V$ satisfy
\[
             c\alpha\le I_k\le V\le I_k+C\alpha .
\]
They have the same order for every list. When $V$ is large
compared with $\alpha$ we identify a common leading term from
the nearly deterministic directions and their row norms.
We also determine the worst order of $V$
for several families. For example, for $P_i=\calN(\theta_i,1)$,
$|\theta_i|\le r$, $r\ge1$, it is
\[
 \sup V\asymp t^2\min\left\{n,r^2,
                   r\sqrt{\log\left(e+\frac n{n-k+r}\right)}\right\}.
\]
The number $n-k$ of missing labels matters even when its proportion
tends to zero. Section~\ref{sec:families} gives all the ranges.

\subsection{Earlier work and the proof strategy}

The determinant for a fixed singular gap has several antecedents.
McCullagh \cite[\S4.3]{McC} identifies the cycles in the expansion
by pairs of partitions. The passage from fixed degrees to the full
sum requires care, as pointed out by Ottolini and Starr
\cite[\S1.1]{OS}. Two short calculations in
Section~\ref{sec:spectral} illustrate why the order of the steps
and the choice of gap matter. The result has been used in the study
of Pal's conjecture \cite{Pal} on Gibbs permutations. See
Tripathi \cite[Proposition 2.3]{Tri} and Duan, Lyu and Powell
\cite[Theorem 7.2 and Corollary 2.15]{DLP}, the latter explicitly
using the operator norm. Ottolini and Starr \cite[Theorem 2.1]{OS}
obtain the positive block case directly. In Section~\ref{sec:complex}
we treat their complex Conjecture A.1 under an additional contraction
hypothesis which allows several oscillating contributions.

For bounded $nD_{ij}$, Divoux and Wang \cite[Proposition 3.1]{DW}
give a self-contained uniform proof with relative error $o(1)$,
using a Gaussian representation of a rook polynomial and Gamma
averaging. For this bounded class Mejia \cite[pp.~56--58]{Mej}
derives the first correction with a remainder of order $n^{-2}$.
See in particular \cite[Proposition A.6 and Lemma A.7]{MejLat}
for both the graph terms and the Gamma correction.
Li \cite[Theorem 2.1]{Li} gives an error adapted to small absolute
line sums. Indeed, if $\max|nD_{ij}|\le C$ and
$\ell$ is the maximum absolute row or column sum of $D$, his error
for $\ell=o(1)$ is $O_C(\ell/n)$. Theorem~\ref{th:third}
recovers this rate since $F^2\le C\ell$ and
$\sum|D_{ij}|^3\le CF^2/n$.
Our main concerns here are nonuniform entries and growing $F$.
The expansion is about the uniform matrix. For an expansion about
a belief propagation solution see Watanabe and Chertkov
\cite[\S\S4--5]{WC}.

The common estimate in the two problems bounds the full permanent
even at a closing gap. Han and Niles-Weed \cite[\S5.2]{HNW}
use a Gaussian representation and the arithmetic--geometric mean
inequality for positive semidefinite matrices. Their subsequent
estimates \cite[Corollaries 1.3--1.5]{HNWe} control centered
coefficients and small marginals.

Several ingredients also occur in recent work on Gyires's
permanent ratio problem. Wang and Zhu \cite[\S4]{WZ} separate
large and small singular directions in Gaussian estimates for
matching coefficients. Wu and Peng \cite[Lemma 5.1]{WP} bound a
Gram permanent by a shifted heat estimate. Of particular relevance
here is the work of Davis with OpenAI Codex \cite{Davis}.
For a doubly stochastic $B$ and $G=BB^{\mathsf T}$, their
bounded norm comparison (1) gives
\[
   \calP(B)\asymp_K \calP(G)\asymp_K
        \big[n\det(I-G+\diag(G_{ii}))\big]^{-1/2}
                 \qquad(\tr G\le K).
\]
Their Gram upper bound (1) and lower bound (1) use related
regularizations with errors of order $\tr G$ in the logarithms.
Their proof of the Gram upper bound (7) already uses radial
loss, random row representatives and conditional variances.

Here we select a basis with probabilities given by squared
minors. Its entropy controls the cost of the selection for
an arbitrary complex subspace. On the small directions we
integrate a quadratic tilt and bound the remaining cost by a
sum of cubes. This distinction matters when $\tr G$ is large
but $\tr G^2$ stays bounded. Together these arguments give the
bound in
Section~\ref{sec:spectral}. In the sampling problem the same
integral distinguishes a large singular direction concentrated
on a few coordinates from a spread out one.

For bounded $F$ we can cut the \emph{complete} polynomial on
a complex disk before separating out cycles. This gives
Theorem~\ref{th:third} in Sections~\ref{sec:graphs} and
\ref{sec:local}. For a large $F$ the number of cycles can itself
be large. The terms outside the cycles can then change the
permanent by an exponential factor. We treat this regime in
Sections~\ref{sec:corr}--\ref{sec:scale}. After integrating a
quadratic form we choose a polynomial change of variables so
that the remaining exponent, including the logarithm of the
Jacobian, is constant to high order. An example in one variable
in Section~\ref{sec:transport} explains the recurrence.

Readers interested in sampling can go directly from the spectral
bounds and the integral in Section~\ref{sec:annuli} to
Section~\ref{sec:channels}. There we apply the bounds to the
overlap matrix with its nonconstant part multiplied by $k/n$.
We compare the rates with those of Liang and Han \cite{LH}
and Dewasurendra \cite{Dew} in the corresponding statistical
models.

\section{Bounds before expansion}\label{sec:spectral}

\subsection{Two different obstructions}

For $4\mid n$, choose real orthogonal unit vectors $u,v$ orthogonal
to $\one$ with entries $\pm n^{-1/2}$, using the four sign pairs
equally often. Set $D=(1-n^{-2})uv^{\mathsf T}$. All eigenvalues
of $D$ vanish, $n|D_{ij}|\le1$, and $P+D$ has strictly positive
entries. Its normalized permanent is asymptotic to
\[
                2^n\binom{n}{n/2}^{-1}\sim\sqrt{\pi n/2}.
\]
Indeed, at coefficient one in place of $1-n^{-2}$ the two sign
classes must match. Those permutations still give a fraction
$(1-1/(2n^2))^n$ of that value. For the upper bound permute the
columns to change $v$ to $u$. The polynomial $\calP(P+zuu^{\mathsf T})$
has nonnegative coefficients, as shown below.
Yet $Z_D(1)\sim n/\sqrt2$. Thus an eigenvalue reading of the gap
in \cite[\S3]{McC} or \cite[Proposition 2.3]{Tri} fails in the
nonnormal case. The example concerns the general matrix statement.
A positive lower bound on $nA_{ij}$ already gives a singular gap
by subtracting a multiple of $P$.

There is a separate issue even for the symmetric matrix
$D=auu^{\mathsf T}$ with $e^{-1}<a<1$ fixed. Inclusion-exclusion
at degree $l$ introduces the factor
\[
                 c_l=\frac{n^l}{(n)_l},\qquad
       (n)_l=n(n-1)\cdots(n-l+1),\quad c_0=1.
\]
As seen in Section~\ref{sec:graphs}, a single cycle of even
length $l$ contributes $c_l a^l/l$. At $l=n$ this grows
exponentially. Replacing $c_l$ by one is useful at low degrees.
Doing so on a sum over all cycle lengths would miss large
cancellations. We will cut the polynomial while those cancellations
are intact.

\subsection{A spectral estimate all the way to one}

The next theorem records both the size of the small singular
directions and the exponent at the large ones. The term $1/n$
in the cutoff keeps the bound finite even when $s=1$.

\begin{thm}[Spectral bounds]\label{th:spec}
Let $D$ have complex entries and zero row and column sums, with $s\le1$.
There are absolute constants $C$ and $c>0$ such that
\begin{align}
 |\calP(P+D)|&\le
 e^{C F^2}\prod_i\max\{1-s_i^2,(1+F^2)/n\}^{-1/2},\label{eq:coarse}\\
 |\calP(P+D)|&\le
 e^{C T+F^2/(2(n-1))}
       \prod_i\max\{1-s_i^2,(1+T)/n\}^{-1/2}.\label{eq:fine}
\end{align}
If $D$ is real symmetric positive semidefinite, then
\begin{equation}\label{eq:low}
 \log\calP(P+D)\ge\frac{n F^2}{2(n-1)}-C T .
\end{equation}
In particular, for such $D$ and $s\le c$,
\[
              \log\calP(P+D)=\frac{n F^2}{2(n-1)}+O(T).
\]
All constants are independent of $F$.
\end{thm}

For $r$ diagonal blocks $P_b$ of equal size $b$, $n=br$,
we have $F^2=T=r-1$ and $\calP(A)=r^n(b!)^r/n!$.
Stirling's formula makes this $b^{(r-1)/2}\exp(O(r))$.
Thus the square roots and the cutoff in \eqref{eq:coarse} both
appear in a family of examples. In the other direction, many
weak singular values can have large total sum. The upper bound
$\prod_i(1-s_i)^{-1}$ for positive semidefinite doubly stochastic
matrices \cite[\S5.2]{HNW} then pays for their first powers.
The trace inequality in \cite[(1) of the trace bound]{Davis}
gives a bound at an operator norm cutoff $q<1$ involving
$\sum_i s_i$ times a coefficient of order $q$ as $q\to0$.
The bounds here sum the squares of the individual modes. We use
\eqref{eq:coarse} for a disk estimate, and the more precise
quadratic term for \eqref{eq:logmarg}.

\begin{cor}\label{cor:disk}
If $s\le1-\delta$, the polynomial
$G(z)=\calP(P+zD)$ has modulus at most $\exp(C_\delta F^2)$
on $|z|\le1+\delta/2$. For $B>0$, cutting its Taylor series
after $C_{\delta,B}(F^2+\log n)$ terms costs $O_{\delta,B}(n^{-B})$
in the sum of absolute values of the omitted coefficients.
If $F\le K$ then, for $L\ge1$,
\[
           \sum_{l>L}|[z^l]G(z)|\ll_{\delta,K} F^2(1+\delta/2)^{-L}.
\]
\end{cor}
\begin{proof}
Apply \eqref{eq:coarse} to $zD$, using
$-\log(1-|z|^2s_i^2)\ll_\delta s_i^2$. The first tail estimate
follows by Cauchy. For small $F$ apply the same argument on
$|z|=1/(2F)$, where the bound is absolute, and use $l\ge2$.
If $F=0$ the assertions are immediate.
\end{proof}

\subsection{The Gaussian representation}

We use standard circular complex Gaussians, with density
$\pi^{-1}e^{-|w|^2}$ in one complex dimension. If $X,Y$ are
jointly centered circular Gaussians, then
\[
       \EE\prod_i X_i\overline{Y_i}=\perm(\EE XY^*).
\]
This follows by expanding the generating function
$\EE\exp(u^{\mathsf T}X+v^{\mathsf T}\overline Y)
=\exp(u^{\mathsf T}(\EE XY^*)v)$. See also
\cite[Lemmas 5.3 and 5.4]{HNW} and \cite[\S3.1]{DW}.
Use left and right singular vectors of $D$ in $\one^\perp$,
with a common Gaussian of variance $s_i$ for each pair, and a
common constant direction $\one/\sqrt n$ with variance one.
The cross covariance is $P+D$ and the two marginal covariances
are $P+(DD^*)^{1/2}$ and $P+(D^*D)^{1/2}$.
By Cauchy--Schwarz it suffices for the upper bounds to estimate
\begin{equation}\label{eq:gauss}
 \calP(P+Q)=\frac{n^n}{n!}\EE\prod_i|X_i|^2,\qquad
 X\sim\Gauss(0,P+Q),
\end{equation}
for Hermitian $Q\ge0$ with eigenvalues $s_i$ on $\one^\perp$
and $Q\one=0$. Expanding the product in the independent Gaussian
coordinates shows that \eqref{eq:gauss} is a polynomial in the
eigenvalues with nonnegative coefficients. Different monomials
in those coordinates are orthogonal. In particular one may delete
singular directions for a lower bound in the positive semidefinite case.

\section{Integrating over annuli}\label{sec:annuli}

The arithmetic--geometric mean inequality in \eqref{eq:gauss}
is nearly an equality only if the moduli are nearly constant.
Each modulus imposes one real constraint, while each coordinate
of a complex Gaussian has two real degrees of freedom. The idea of bounding the integral through selected rows
and their conditional radial densities appears in \cite[eqs.~(7)--(8) in the Gram upper bound]{Davis}.
We will recover half a determinant for any isometry. The difficulty
is that an orthonormal basis of a subspace can have many very
small rows, and the constraints on those rows are dependent.

\begin{lem}[An integral on a complex subspace]\label{lem:annuli}
Let $U:\C^r\to\C^n$ be an isometry, $B$ a positive definite
Hermitian $r\times r$ matrix and $c>0$. With Lebesgue measure
in real dimension $2r$,
\[
 \int_{\C^r}\exp\left(-z^*Bz-c\sum_i(|(Uz)_i|-1)^2\right)
          \frac{\dd z}{\pi^r}\le C_c^r\det(B)^{-1/2}.
\]
\end{lem}

\begin{proof}
Write the $i$th row as $\sqrt{p_i}\,u_i$ with $\|u_i\|=1$,
for every nonzero row. Each zero row contributes $e^{-c}$,
so omitting these factors gives an upper bound.
Set $f_i(w)=\exp(-c(|w|-1/\sqrt{p_i})^2)$. If
$Z\sim\Gauss(0,B^{-1})$, it suffices to show
\begin{equation}\label{eq:holdergoal}
       \EE\prod_i f_i(u_i Z)^{p_i}\le C_c^r\det(B)^{1/2}.
\end{equation}
Indeed the Gaussian integral without the factors $f_i$ is
$\det(B)^{-1}$.

Choose a set $I$ of $r$ rows with probabilities
$w_I=|\det U_I|^2$. This is the projection determinantal
process of $UU^*$, cf.\ \cite[\S2, Lemma 17]{HKPV}. Only its one-point
probabilities will be needed. By Cauchy--Binet,
\[
  \det(U^*\diag(x_i)U)=\sum_I w_I\prod_{i\in I}x_i .
\]
At $x_i=1$ this gives total mass one. Its first derivatives
there give $\sum_{I\ni i}w_I=p_i$. H\"older's inequality therefore
bounds the left side of \eqref{eq:holdergoal} by
\[
                  \prod_{I:w_I>0}
                    \left(\EE\prod_{i\in I} f_i(u_i Z)\right)^{w_I}.
\]

For $W$ a translate of a centered circular Gaussian of variance
$v>0$, $|W|$ has density bounded by $C/\sqrt v$. To see this,
the length of a circle inside any disk of radius $a$ is $O(a)$.
For circles of radius at most $2a$ use the circumference, and
otherwise use the chord bound on the arc in the disk. Integrate
the Gaussian density over the circle in annuli of successive
width $\sqrt v$ centered at the mean. Summing
$C(j+1)e^{-j^2}/\sqrt v$ gives the claim.
Thus $\EE f_i(W)\le C_c/\sqrt v$, independently of $p_i$.

For fixed $I$ write $u_I$ for the square matrix of normalized
rows. Reveal the coordinates of $u_I Z$ in any order.
Their conditional variances have product
$|\det u_I|^2/\det B$ by Gaussian elimination. Integrating
the factors in reverse order bounds the corresponding expectation
by $C_c^r\det(B)^{1/2}/|\det u_I|$. The remaining loss is controlled
by entropy. With $0\log0=0$,
\[
 \sum_{w_I>0} w_I\log|\det u_I|^{-1}
  =\frac12\left(-\sum_I w_I\log w_I+\sum_i p_i\log p_i\right)
  \le -\frac12\sum_i(1-p_i)\log(1-p_i)\le\frac r2 .
\]
The first inequality follows by comparing the law of the
indicators with independent Bernoulli variables of means $p_i$,
or directly by Jensen applied to the ratio of the two masses.
This proves \eqref{eq:holdergoal}.
\end{proof}

\subsection{How the integral enters the permanent}

Define $L(h)=\sum_i(|h_i|-1)^2$ for $h\in\C^n$.
We isolate the analytic estimate used for the small directions.

\begin{lem}[Small covariance]\label{lem:small}
There are absolute constants $\beta,c,C>0$ such that if
$Y\sim\Gauss(0,V)$, $\|V\|_{\op}\le 2\beta$ and $Vh=0$, then
\begin{equation}\label{eq:small}
 \EE\prod_i|h_i+Y_i|^2
 \le\exp\left(\|h\|^2-n-cL(h)+\tfrac12\tr V^2+C\tr V^3\right).
\end{equation}
If $h=\one$ and $V$ is real, the left side is at least
$\exp(\tfrac12\tr V^2-C\tr V^3)$.
\end{lem}

We prove the lemma in Section~\ref{sec:tilt}. For now write the
Gaussian of \eqref{eq:gauss} as $h+Y$, where $h=Uz$ consists of
the constant mode and the modes $s_i>\beta$. The columns of $U$
are the corresponding orthonormal eigenvectors. The remaining
modes have covariance $V$. The two vectors are independent.
There are $r=1+\#\{i:s_i>\beta\}$ columns of $U$.
Multiply \eqref{eq:small} by the density of $z$ and the permanent
normalization. The term $\|h\|^2$ cancels the constant direction's
Gaussian decay exactly. By Stirling's formula this gives
\begin{align}
 \calP(P+Q)&\le \frac{C}{\sqrt n}
   \exp(\tfrac12\tr V^2+C\tr V^3)
     \prod_{s_i>\beta}s_i^{-1}\ \mathcal I,\label{eq:preserve}\\
 \mathcal I&=\int_{\C^r}
 \exp\left(-\sum_{s_i>\beta}(s_i^{-1}-1)|z_i|^2
                       -cL(Uz)\right)\frac{\dd z}{\pi^r} .\nonumber
\end{align}
We keep this integral for the testing problem, where the geometry
of the eigenvectors matters.

To obtain a spectral bound take $a=c_1(1+T)/n$ with a sufficiently
small absolute $c_1>0$. Since $\|z\|^2\le 2n+2L(Uz)$ and
$1+T\le n$, we may add $a$ to every precision in the exponent
at a cost of $\exp(2an)$ and half the $L$ term. Apply
Lemma~\ref{lem:annuli}. The constant direction contributes
$1/\sqrt{na}=O(1)$ after the normalization in \eqref{eq:preserve}.
Every other direction contributes at most a constant times
$\max(1-s_i^2,(1+T)/n)^{-1/2}$, including its density factor.
If $r\ge2$ then $r\ll T$, absorbing all constants.
The cost $\tfrac12\tr V^2$ is covered by the small factors
since $-\log(1-s_i^2)\ge s_i^2$. If the cutoff affects any
of them then $1+T\ge(1-\beta^2)n$, and $O(T)$ suffices instead.
This proves \eqref{eq:fine} when $r\ge2$. Replacing $T$ by $F^2$
in the choice of $a$ and absorbing the small modes proves
\eqref{eq:coarse} in the same case. When $r=1$ we need a separate
calculation to keep the coefficient of $F^2$ exact, even if
$F$ tends to zero.

\section{A quadratic change of Gaussian measure}\label{sec:tilt}

The naive estimate $\log|w|^2\le |w|^2-1$ in
Lemma~\ref{lem:small} would cost $\tr V$. When $V$ has many
small eigenvalues this can be much larger than $\tr V^2$.
Harmonicity removes the linear trace cost. To get the coefficient
$1/2$ we integrate the quadratic part of the logarithm exactly.

\subsection{An exponential estimate for the remainder}

For a standard real Gaussian vector $g$ and a smooth real $R$,
the rotation inequality of Pisier \cite[Theorem 1.1]{BV} gives
\begin{equation}\label{eq:pisier}
 \EE e^{R-\EE R}\le\EE\exp(\pi^2|\nabla R|^2/8).
\end{equation}
Indeed center using an independent copy by Jensen and integrate the
derivative along $g\cos u+g'\sin u$, $0\le u\le\pi/2$.
Jensen in $u$ and independence of position and velocity give
\eqref{eq:pisier}. We need the following version with no additive
constant in the logarithm.

\begin{lem}\label{lem:smallhess}
If $\sup\|\nabla^2 R\|_{\op}$ is smaller than an absolute constant,
then
\[
   \log\EE e^R\le \EE R+
          C\left(|\EE\nabla R|^2+\EE\|\nabla^2R\|_{\HS}^2\right).
\]
\end{lem}
\begin{proof}
Let $X=|\nabla R|$, $b=\EE X^2$, and $\ell$ be the stated bound
on the Hessian. For smooth functions of at most polynomial growth
with derivatives of at most polynomial growth, Gaussian integration
by parts gives
\[
 \Cov(f(g),h(g))=
 \int_0^1\EE\langle\nabla f(g),\nabla h(ug+\sqrt{1-u^2}g')\rangle\,\dd u.
\]
Differentiate the expectation of the product under this coupling
and integrate from independence to identity. Applied to each
component of the gradient, this gives
$b\le|\EE\nabla R|^2+\EE\|\nabla^2R\|_{\HS}^2$.
Applied to $X$ and $X^{2p-1}$, regularizing the norm by
$\sqrt{X^2+\eta^2}$ and letting $\eta\downarrow0$, it gives
\[
 \EE X^{2p}\le \sqrt b\,\EE X^{2p-1}
               +(2p-1)\ell^2\EE X^{2p-2}.
\]
Cauchy and Young bound this by
$(b+6(p-1)\ell^2)\EE X^{2p-2}$ for $p\ge2$.
Starting from $\EE X^2=b$ and summing the exponential series
yields
\[
   \EE e^{aX^2}\le (1-6a\ell^2)^{-b/(6\ell^2)}
               \qquad(0\le6a\ell^2<1),
\]
with limit $e^{ab}$ for $\ell=0$. Now use \eqref{eq:pisier}.
\end{proof}

\subsection{Integrating the quadratic part}

Choose a real smooth majorant $f$ of $\log|w|^2$ on the plane,
equal to it for $|w|\ge1/2$, such that
\begin{equation}\label{eq:f}
 f(w)\le |w|^2-1-\tfrac14(|w|-1)^2 .
\end{equation}
Indeed $2\log r\le 2r-2=r^2-1-(r-1)^2$.
On $|w|\le1/2$ interpolate smoothly with the constant $-5/4$,
using just the constant near zero. All derivatives of positive
order are bounded. With $d_i=||h_i|-1|$ and $M_i=\nabla^2 f(h_i)$,
\[
 |\nabla f(h_i)-2h_i|\le C d_i,\qquad
 \|M_i\|_{\op}\le 2+C\min(d_i,1),\qquad
 \tr M_i=0\quad(d_i<1/2).
\]
These follow from the derivatives on the unit circle and
harmonicity off the cutoff.

Use real coordinates for the complex Gaussian, writing $Y=Bg$
and $K=BB^{\mathsf T}$. The $ij$ block of $K$ represents
multiplication by $V_{ij}/2$ on the plane.
Write $M=\diag(M_i)$ in blocks and $A_0=B^{\mathsf T}MB$.
Exponential tilting by $g^{\mathsf T} A_0 g/2$ changes the
covariance of $g$ to $\Sigma=(I-A_0)^{-1}$.
The logarithm of its normalizing factor is
\begin{equation}\label{eq:quad}
   \tfrac12\tr A_0+\tfrac14\tr A_0^2+O(\tr V^3).
\end{equation}
In fact $\|A_0\|_{\op}\ll\beta$, and
$\|A_0\|_{S_3}^3\le\|M\|_{\op}^3\|B\|_{S_6}^6\ll\tr V^3$
by H\"older for Schatten norms, where $S_p$ uses the $\ell^p$
norm of singular values.

Set $v_i=V_{ii}$ and $w_i=(V^2)_{ii}$. The first trace in
\eqref{eq:quad} is $O(\beta L(h))$. For the second, expand
$\tr(MKMK)$ in blocks and use
$\|K_{ij}\|_{\HS}^2=|V_{ij}|^2/2$. This gives, for every $\eps>0$,
\[
 \tr A_0^2\le2\tr V^2+C\sum_i d_i w_i
        \le 2\tr V^2+\eps L(h)+C_\eps\tr V^4.
\]
This last inequality uses $\sum w_i^2\le\tr V^4$.
When $h=\one$ and $V$ is real, $M_i=\diag(-2,2)$ in
real and imaginary order, so the exact logarithm in
\eqref{eq:quad} is $-\frac12\log\det(I-V^2)$.

\subsection{Why the remaining cost is cubic}

Expectations in this subsection use the tilted law. Its covariance
for $Y$ is $K'=B\Sigma B^{\mathsf T}$, and
\[
      -CK^2\le K'-K\le CK^2 .
\]
This follows from $\Sigma-I=A_0+A_0\Sigma A_0$ and
$\|B\Sigma B^{\mathsf T}\|_{\op}\ll\beta$. Hence the marginal
covariance on plane $i$ is $v_i I_2/2+O(w_i)$ in operator norm.
We will use
\begin{equation}\label{eq:diag}
         v_i^3\le v_i w_i\le (V^3)_{ii}.
\end{equation}
These inequalities follow by applying the moment inequalities
to the spectral measure of $V$ at the $i$th coordinate.

Write $g=\Sigma^{1/2}\xi$ with $\xi$ standard and define
\[
 R(\xi)=\sum_i\{f(h_i+Y_i)-f(h_i)\}-\tfrac12Y^{\mathsf T}M Y .
\]
The expectation of $R$ is $O(\beta^2 L(h)+\tr V^3)$.
To see this, expand to degree five. The odd terms vanish and
the quadratic term was removed. The fourth degree contribution
with covariance $v_i I_2/2$ is a constant times
$v_i^2\Delta^2 f(h_i)$, where $\Delta$ is the Laplacian.
It vanishes for $d_i<1/2$. Changing the covariance costs
$O(v_i w_i)$ by the Gaussian fourth moment formula, since
$w_i\le 2\beta v_i$. The sixth order remainder costs $O(v_i^3)$.
Now sum using \eqref{eq:diag}.

The two derivative estimates we need are
\begin{equation}\label{eq:remainder}
 |\EE\nabla R|^2\ll\beta\{L(h)+\tr V^3\},\qquad
 \EE\|\nabla^2 R\|_{\HS}^2\ll\tr V^3.
\end{equation}
For the first, $B^{\mathsf T}h=0$ by $Vh=0$, so we can subtract
$2h$ from the gradient in the $Y$ coordinates. The resulting mean
in plane $i$ is $O(d_i+w_i+v_i^2)$ by Taylor expansion through
degree three. Indeed the second-order term from the circular part
of the covariance is proportional to $v_i\nabla\Delta f(h_i)$,
again zero for $d_i<1/2$. Multiplication by
$\Sigma^{1/2}B^{\mathsf T}$ proves the first bound.
For the second let $M'$ be the block diagonal change in Hessian
from $h$ to $h+Y$. Its blocks have norms $O(|Y_i|)$. By Cauchy,
\[
 \|B^{\mathsf T}M'B\|_{\HS}^2
     =\tr(M'KM'K)\le\tr((M')^2 K^2).
\]
The mean of the right side is $O(\sum_i v_i w_i)$.
The two outer factors $\Sigma^{1/2}$ are bounded.
This proves \eqref{eq:remainder}, and boundedness of the second
derivatives also gives $\sup\|\nabla^2R\|_{\op}\ll\beta$.

Apply Lemma~\ref{lem:smallhess}. Adding the constant contribution
from \eqref{eq:f} and the tilt \eqref{eq:quad}, and choosing
$\eps$ and then $\beta$ small, leaves a negative multiple of
$L(h)$. This proves \eqref{eq:small}.
For the lower bound at $h=\one$, $V$ real, use Jensen on the
remainder with the true logarithm. Replacing $f$ by that logarithm
costs $O(v_i^3)$ in expectation on each plane. For $v_i>0$ the
tilted density on $|1+Y_i|<1/2$ is $O(v_i^{-1}e^{-c/v_i})$
since $K'$ is comparable to $K$, and the logarithm is integrable
on the disk. For $v_i=0$ there is no cost. The exact normalizing
factor above completes the proof of Lemma~\ref{lem:small}.

\section{The constant direction}\label{sec:constant}

We finish Theorem~\ref{th:spec}. Suppose first that all the
nonconstant eigenvalues of $Q$ in \eqref{eq:gauss} are
$\le\beta$. Write $x$ for the squared modulus of the standard
complex Gaussian in the constant direction. Rotate by its phase
and take out $(x/n)^n$. The factor $x^n/n!$ changes its
exponential density to a Gamma density. Thus
\begin{equation}\label{eq:gamma}
 \calP(P+Q)=\EE_x B_x(1),\qquad
 B_x(z)=\EE_Y\prod_i|1+\sqrt{zn/x}\,Y_i|^2,\quad z\ge0,
\end{equation}
where $x$ has density $e^{-x}x^n/n!$ and $Y\sim\Gauss(0,Q)$
is independent of $x$. By circularity this defines a polynomial
in $z$ with nonnegative coefficients. Write $a=F^2/2$,
$\lambda=(n/x)^2$ and $\bar\lambda=\EE\lambda=n/(n-1)$.
The constant coefficient is one, the linear coefficient vanishes
since $\sum Y_i=0$, and the quadratic coefficient is
\[
   \frac{\lambda}{4}\EE\left|\sum_i Y_i^2\right|^2
          =\frac{\lambda}{2}\sum_{i,j} Q_{ij}^2\le a\lambda.
\]
Equality holds for real $Q$. On $x\ge n/2$, Lemma~\ref{lem:small}
bounds $B_x(1)$ above by $\exp(a\lambda+CT)$, and below by
$\exp(a\lambda-CT)$ in the real case.

\subsection{The lower Gamma tail}

On $x<n/2$ we keep the first three coefficients exactly. For
$F>0$ put $R=\max(1,\beta/F)$. The arithmetic mean of the factors
in \eqref{eq:gamma} at $z=R$ is $1+R\|Y\|^2/x$. Using
$y^n/n!\le(3/2)^{-n}e^{3y/2}$ gives
\[
 \EE_x\big[\ind_{x<n/2} B_x(R)\big]
  \le 2e^{-n(\log(3/2)-1/4)}\det(I-3RQ/2)^{-1}
  \ll e^{-c n}.
\]
Indeed $R\|Q\|_{\op}\le\beta$ and $R\tr Q\le\beta n$.
Shrink $\beta$ if necessary. The contribution at $z=1$ of
degrees at least three on this domain is
$O(R^{-3}e^{-c n})=O(T)$, using $F^3\le\sqrt n\,T$.
Keeping the low degrees matters for arbitrarily small $F$.

\subsection{Averaging and the exact quadratic term}

Let $\lambda_0=\min(4,\lambda)$. We use
\begin{equation}\label{eq:gammat}
 \EE e^{a\lambda_0}\le
   \exp(a\EE\lambda_0+C a^2/n),\qquad
 \EE[(1+\lambda)\ind_{x<n/2}]\ll e^{-cn}.
\end{equation}
For the first bound, the Gamma moment generating function
$(1-u)^{-n-1}$ gives
$\PP(|x/n-1|>v)\le C e^{-cnv^2}$ for $0<v\le4$ by Chernoff's
inequality. The truncated function of $x/n$ is bounded and
Lipschitz. The difference of two independent copies therefore
has even moments of order $2j$ bounded by $j!(C/n)^j$.
Center by Jensen using the copy and sum the exponential series,
using $(j!)^2\le (2j)!$. The second bound follows from the
same Gamma estimate with shape $n+1$ or $n-1$.

For the upper bound in \eqref{eq:gamma} it follows that
\[
 \calP(P+Q)\le e^{CT}
   \left(\EE e^{a\lambda_0}+a\EE(\lambda-\lambda_0)\right)+O(T)
     \le \exp(a\bar\lambda+C'T).
\]
Here $1+a\lambda\le e^{4a}+a(\lambda-4)$ on the small domain,
and $a^2/n\le T$ by Cauchy and $s_i\le1$.

For real $Q$, take out $e^{-CT}$ on both domains. We have the
lower bounds $1+a\lambda$ for $x<n/2$ and $e^{a\lambda}$
otherwise. If $a\le1$, compare both with the tangent
$e^{a\bar\lambda}(1+a(\lambda-\bar\lambda))$. On the small domain
the loss is at most $C a^2(1+\lambda)$ by Taylor in $a$
and $\bar\lambda\le2$. Thus the mean is at least
$e^{a\bar\lambda}-O(a^2/n)$ and also at least one.
If $a>1$, retain only $x\ge n/2$ and use conditional Jensen.
By \eqref{eq:gammat} the logarithmic loss from $a\bar\lambda$ is
$O((1+a)e^{-cn})=O(a^2/n)$. This proves
\eqref{eq:low} for small eigenvalues.

Since $\beta$ is small and $n\ge2$, $(1+T)/n\le1-\beta^2$
in this case. Expanding $-\log(1-s_i^2)$ proves both
upper bounds of Theorem~\ref{th:spec}, with \eqref{eq:coarse}
also following directly from the upper bound on the logarithm.
The case $F=0$ is exact. Finally for real $Q$ with large
eigenvalues, discard the directions $s_i>\beta$ for the lower
bound by \eqref{eq:gauss}. The loss in $F^2$ is at most $T/\beta$.
This finishes Theorem~\ref{th:spec}.

\section{Cycles and excess}\label{sec:graphs}

We return to a general complex $D$ with zero line sums. Throughout
Sections~\ref{sec:graphs}--\ref{sec:scale} assume $s\le1-\delta$.
Set $G(z)=\calP(P+zD)$. Choosing $l$ perturbed rows in the
permanent gives the exact identity
\begin{equation}\label{eq:inj}
  [z^l]G(z)=c_l\,b_l,\qquad
  b_l=\frac1{l!}\sum_{i_1,\ldots,i_l\ {\rm distinct}}
              \sum_{j_1,\ldots,j_l\ {\rm distinct}}
                      \prod_{a=1}^l D_{i_a j_a}
  \qquad(0\le l\le n).
\end{equation}
The remaining rows give $(n-l)!$ permutations. We use the
right side defining $b_l$ for all $l\ge0$, when it vanishes
for $l>n$.

\subsection{The graph represented by a pair of partitions}

For a set partition of $[l]$, identify all indices in each block.
Weight a block of size $d$ by $(-1)^{d-1}(d-1)!$. Summing
over partitions imposes distinctness. Indeed for an equality
class of size $a$ the sum of these weights is the sum of
the signs of all permutations of $a$ elements, hence is zero
unless $a=1$. Apply this procedure independently to the two
sides of \eqref{eq:inj}, as in McCullagh \cite[\S4]{McC}.

Equivalently take two permutations $\sigma,\tau$ of $[l]$.
The cycles of $\sigma$ are row vertices and those of $\tau$
column vertices. Edge $a$ joins the two cycles containing $a$.
The cyclic ordering at a vertex records the permutation on
that block. Attach $D_{ij}$ to an edge between row label $i$ and
column label $j$, multiply and sum over \emph{all} vertex labels.
Denote the resulting contraction by $w(\Gamma)$.
A vertex of degree one makes it zero. Permuting the edge names
now cancels $l!$ up to automorphisms. Thus
\begin{equation}\label{eq:maps}
  b_l=\sum_{\Gamma}\frac{(-1)^{v(\Gamma)}w(\Gamma)}
                                {|\operatorname{Aut}\Gamma|},
\end{equation}
over isomorphism classes with $l$ edges, all degrees at least
two, and no isolated vertices. The number of vertices is $v(\Gamma)$.
Automorphisms preserve colors and cyclic orders. The sign is
$(-1)^{2l-v(\Gamma)}$. The empty graph contributes one.

The \emph{excess} of a graph with $l$ edges is $l-v(\Gamma)$.
It is the sum over vertices of $(\deg-2)/2$.
A connected graph of excess zero is an alternating cycle.
For length $2p$ its contraction is $\tr((D^{\mathsf T}D)^p)$
and it has $2p$ automorphisms, including for $p=1$ when it
consists of two parallel edges. Its sign is positive.
A multiset of such cycles has generating function $Z_D$ in
\eqref{eq:Z}. Indeed $j$ identical components contribute the
$j$th power of their separate weights divided by $j!$, since
the automorphisms can permute the copies.

For $r\ge1$ let $C_r(z)$ sum the weights in \eqref{eq:maps}
times $z^l$ over connected graphs of excess $r$. Put
\begin{equation}\label{eq:excess}
 \sum_{r\ge0} y^r B_r(z)=
      \exp\left(\sum_{r\ge1} y^r C_r(z)\right).
\end{equation}
Thus $B_0=1$, $B_1=C_1$, and the component rule gives
\begin{equation}\label{eq:series}
                  \sum_{l\ge0} b_l z^l=Z_D(z)\sum_{r\ge0}B_r(z).
\end{equation}
This is a formal identity in $z$. For a given coefficient the
sum is finite. No convergence of the full sum in $r$ is needed.

\subsection{Suppressing vertices of degree two}

For $f(z)=\sum f_l z^l$ use
$\|f\|_R=\sum_l |f_l|R^l$. Set $R_0=1+\delta/2$.
The trace bound
$|\tr((D^{\mathsf T}D)^p)|\le F^2 s^{2p-2}$
follows by using the Hilbert--Schmidt norm on two factors
and the operator norm on the rest. In particular
\begin{equation}\label{eq:cyclebound}
             \|Z_D\|_{R_0}\le \exp(C_\delta F^2).
\end{equation}

In a graph with no cycle components, replace every maximal
path through vertices of degree two by one edge. The resulting
multigraph, which we call the core, can have loops and parallel
edges. Keep the endpoint colors, the cyclic orders and the path
lengths. These data reconstruct the original graph, subject to
the parity imposed by the endpoint colors. For excess $r$ the
core has $v\le2r$ vertices and $e=v+r\le3r$ edges since its
minimum degree is three, counting a loop twice.
There are at most $(Cr)^{Cr}$ possibilities before assigning
lengths, even if we number all half-edges. One can assign the
half-edges to numbered vertices, order them and pair them.

Write $a_i$ and $b_j'$ for the Euclidean row and column norms
of $D$, and $u_i$ for the appropriate one at an endpoint of
a given color. Summing the internal labels of a path of length
$p$ gives a kernel $H$ which is an alternating product of $D$
and $D^{\mathsf T}$, in the order determined by the starting
color. In particular
\begin{align}
 \|H\|_{\op}&\le s^p,\qquad \|H\|_{\HS}\le F s^{p-1},\qquad
       \|H_{i\cdot}\|_2\le u_i s^{p-1},\label{eq:path}\\
 |H_{ij}|&\le u_i u_j s^{p-2}\quad(p\ge2).\nonumber
\end{align}
The same endpoint bound holds for columns. We may extract
$(1-\delta)^{(p-2)_+}$ on every edge, work with the remaining
bounds in \eqref{eq:path} with the powers of $s$ replaced by
one, and then sum all lengths at $R_0$ for a cost
$C_\delta$ per edge. In particular a loop uses a path of
length at least two. Its remaining values are bounded by $u_i^2$
and their sum in modulus by $F^2$.

\section{A local error bound}\label{sec:local}

We first allow a bounded amount of squared mass to concentrate
on an exceptional set of entries. No normalized maximum entry
appears in the following bound.

\begin{thm}\label{th:local}
Let $F\le K$ and $s\le1-\delta$. With complex entries allowed,
\[
 \calP(P+D)=Z_D(1)+O_{\delta,K}(F^2/n+J),\qquad
 J=\sum_{ij}|D_{ij}|^3+\sum_i a_i^4+\sum_j (b_j')^4.
\]
In particular the error tends to zero if the maximum row and
column Euclidean norm tends to zero.
\end{thm}

For real nonnegative $A=P+D$ each absolute line sum of $D$ is
at most two. In a row,
$(\sum_j |D_{ij}|^2)^2\le \sum_j |D_{ij}|\sum_j |D_{ij}|^3$.
The column bound is the same, and $Z_D(1)\ge1$. Thus this theorem
implies Theorem~\ref{th:third}. For general complex entries a
bounded fourth moment of $nD_{ij}$ under uniform sampling of
$(i,j)$ gives $J=O(1/n)$, by Cauchy.

\subsection{The cost of a single branch}

Use the remaining kernels of \eqref{eq:path}, after extracting
the geometric factors. For a graph of minimum degree two with
$e$ edges including $b$ loops, the absolute contraction is at
most $F^{e+b}$. To see this, sum
one vertex at a time. At a vertex of degree $d$ apply H\"older
with $d$ exponents equal to $d$, then bound each norm by the
quadratic norm. A loop factor is split into two copies of the
square root of its absolute value. Each copy has quadratic
norm at most $F$ since the loop is bounded by $u_i^2$.
Thus a loop costs $F^2$. An edge whose first endpoint
has been summed now carries a function of its second endpoint,
bounded by the corresponding $u_i$ with quadratic norm at most
$F$. It still takes one place in H\"older there. This proves the
bound by induction, including disconnected graphs.

If all degrees are at least three and the graph is nonempty,
we can save $J$ in place of a bounded factor. Work in a single
component. Keeping a vertex of degree $d\ge4$ to the end
gives $\sum_i u_i^d\le\sum_i u_i^4$ since $u_i\le s\le1$.
For a cubic graph, keep two nonadjacent vertices if possible.
Their two sums of cubes cost at most $F^2J$ by Cauchy.
If two vertices are joined by just one edge we may keep these
two instead. The remaining bound, up to factors for other
edges, is
\[
                    \sum_{ij} u_i^2|H_{ij}|u_j^2\le FJ
\]
by the Hilbert--Schmidt bound. The two occurrences of $u$ may
refer to different colors. If neither choice exists the component
consists of two vertices joined by three parallel edges.
Apply H\"older with exponent three to their kernels.
For length one the cubic sum is part of $J$. For longer paths
use $|H_{ij}|\le(u_i^2+u_j^2)/2$ on one factor and the row
and column bounds of \eqref{eq:path} on the other two.
It follows that for each fixed $r\ge1$,
\begin{equation}\label{eq:J}
                 \|B_r\|_{R_0}\ll_{\delta,K,r} J .
\end{equation}

\subsection{Paying for many branch vertices}

Put $\eta=\max(n^{-1/2},\max_i a_i,\max_j b_j')$.
For a core of excess $r$, delete a maximal set of edges
leaving all degrees at least two. If $t$ edges were deleted
there are at most $2t$ vertices now of degree two.
No remaining edge can join distinct vertices both of degree
at least three. A loop at such a vertex requires degree exactly
three, by maximality. Thus the excess of its degree over two
is at most its number of edges to degree two vertices.
Summing gives $2(r-t)\le4t$, or $t\ge r/3$.

Every deleted edge costs at most $\eta$ by its supremum norm.
With $b'$ surviving loops the residual graph contributes
at most $F^{e-t+b'}$. This exponent is at least two since
a single remaining edge must be a loop. It is at most
$2e\le6r$, so we can keep $F^2$ and pay at most
$\max(1,K)^{6r}$ for the other factors.
Consequently, for a constant $C=C_{\delta,K}$,
\begin{equation}\label{eq:eta}
                 \|B_r\|_{R_0}\le F^2(Cr)^{Cr}\eta^{r/3}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:local}]
We may suppose $\eta$ sufficiently small. If a row or column
norm is bounded below, $J$ is bounded below and
Corollary~\ref{cor:disk} suffices. For bounded $n$ the error is
$O_{\delta,K}(F^2)$ by that corollary, since the constant terms
agree and the linear terms vanish.

First cut $G$ at $L=\lceil C_{\delta,K}\log(1/\eta)\rceil$
with error $O(F^2\eta^4)$ by Corollary~\ref{cor:disk}.
For $l\le L$ we have $c_l=1+O(l^2/n)$ since $L=O(\log n)$.
By \eqref{eq:cyclebound} the norm of $Z_D-1$ at $R_0$ is
$O_{\delta,K}(F^2)$, by the same trace estimate.
Thus for the cycle components alone, replacing $c_l$ by one
costs $O_{\delta,K}(F^2/n)$ and extending the series costs
$O_{\delta,K}(F^2\eta^4)$. Enlarge the cutoff constant as needed.

In the other terms of \eqref{eq:series} we need only $r\le L$.
Use \eqref{eq:J} for $r<24$.
For $24\le r\le L$, $(Cr)^{Cr}\le\eta^{-r/6}$ once $\eta$
is sufficiently small. Summing \eqref{eq:eta} gives
$O(F^2\eta^4)$. The factors $c_l$ are bounded throughout
and the cycle factor has bounded norm. Since
$F^2\eta^4\ll_K F^2/n+J$, the result follows.
\end{proof}

\section{Any fixed number of terms}\label{sec:orders}

The factor $c_l$ reintroduces a dependence between components.
To keep track of it, define
\[
   p_j(l)=[y^j]\prod_{a=0}^{l-1}(1-ay)^{-1},\qquad
   \mathcal D=z\frac{\dd}{\dd z}.
\]
For each $j$ this defines a polynomial in $l$ of degree at most
$2j$. Indeed the formal logarithm has coefficients
$j^{-1}\sum_{a<l}a^j$ for $j\ge1$, of degree $j+1$.
In particular $p_0=1$ and $p_1(l)=l(l-1)/2$.

\begin{thm}\label{th:all}
Fix an integer $q\ge1$. Suppose that $D$ is complex,
$s\le1-\delta$ and the entries satisfy
$n^{-2}\sum_{ij}|nD_{ij}|^{6(q+1)}\le K$. Then
\[
  \calP(P+D)=
     \sum_{r+j\le q} n^{-j}
     \left[p_j(\mathcal D)\{Z_D(z) B_r(z)\}\right]_{z=1}
              +O_{\delta,K,q}(n^{-q-1}).
\]
The term indexed by $(r,j)$ is $O_{\delta,K,q}(n^{-r-j})$.
\end{thm}

This is an expansion in functions of the actual matrix.
The entries need not converge as $n$ varies. For a fixed
$r$ only finitely many cores occur. Summing their paths uses
geometric matrix series, odd or even according to the colors,
as we illustrate for $r=1$ below. One may first name all
half-edges of a core and then divide out symmetries. In
particular, if lengths are assigned before taking a quotient,
the sum of their weights over orbits with inverse stabilizer
weights equals the sum over all assignments divided by the
order of the core automorphism group.

\begin{proof}
Let $p=6(q+1)$. The moment hypothesis bounds $F$ and also
bounds the $L^p$ norms of $n|D_{ij}|$, $\sqrt n\,a_i$ and
$\sqrt n\,b_j'$ under uniform indices, by Jensen in the last
two cases. The corresponding suprema are $O_K(n^{2/p})$,
$O_K(n^{1/p})$ and $O_K(n^{1/p})$.

For a core with $e$ edges and $v=e-r$ vertices, sum its labels
using independent uniform indices, multiplying by $n^v$.
Extract $n^{-1}$ per edge and the geometric length factors
of \eqref{eq:path}. Each edge costs either one factor $n|D_{ij}|$
or two factors of type $\sqrt n\,u_i$ at its endpoints.
An edge of length one joins distinct vertices, and the bound
with two factors applies also to loops. Count a cost of two
units for the first type and one for each factor of the second.
The total cost is $2e$. If $2e\le p$, use H\"older with reciprocal
exponents equal to the costs divided by $p$ (and a constant
factor one if necessary). If $2e>p$, apply the same argument to
the powers $p/(2e)$ of all factors, using their suprema for the
remaining powers. This loses at most $C_K^e n^{(2e/p-1)_+}$.
Including the label sums, path lengths and core count gives
\[
           \|B_r\|_{R_0}
        \le (Cr)^{Cr}n^{-r+(r/(q+1)-1)_+}\qquad(r\ge1).
\]
In particular for $r\le q$ this is $O_{\delta,K,q}(n^{-r})$.

Cut the full polynomial at $L=\lceil C_{\delta,K,q}\log n\rceil$
by Corollary~\ref{cor:disk}. For $q+1\le r\le L$ the last
bound sums to $O_{\delta,K,q}(n^{-q-1})$. Indeed the first
term has this order and the exponent of $n$ then decreases by
$q/(q+1)$ per step, dominating the ratios $O((Cr)^{C'})$
of the prefactors. For $l\le L$ and $r\le q$ the error in
$c_l$ after degree $q-r$ in $1/n$ is
$O_q((l^2/n)^{q+1-r})$. To see this use the nonnegative
coefficients of the product defining $p_j$ at $y=1/(2l^2)$
for $l\ge1$, where the product is bounded.
The norm at $R_0>1$ absorbs the powers of $l$, and we can
complete each truncated series after enlarging the cutoff
constant. The operator $p_j(\mathcal D)$ multiplies its
coefficient of degree $l$ by $p_j(l)$. This proves the formula.
\end{proof}

\section{Repeated complex blocks}\label{sec:complex}

For a fixed complex matrix $B$ of size $a$, repeat every entry
in an $n\times n$ block. Theorem~\ref{th:local} gives an immediate
answer if a diagonal scaling with all line sums one has a strict
singular gap. There can also be oscillations at a zero gap.
We give a case of Conjecture A.1 of Ottolini and Starr
\cite[Appendix A]{OS} which includes all their two by two
oscillatory examples. The extra hypothesis is the existence
of a contraction among the scalings.

A scaling is given by $v,w\in(\C\setminus\{0\})^a$ such that
$S=\diag(v)B\diag(w)$ has all line sums one. Its weight is
$W_S=(\prod_i v_i w_i)^{-1}$. Count pairs modulo
$(v,w)\mapsto(\lambda v,\lambda^{-1}w)$.
We use $S$ to denote the scaling, including this equivalence
class. A dominant scaling maximizes $|W_S|$. We assume the
maximum is attained. The simple type condition of \cite{OS}
is that at every dominant scaling
\begin{equation}\label{eq:realgap}
                 \|\Re S-P_a\|_{\op}<1 .
\end{equation}
Here $\Re$ is entrywise. Indeed on the two constant directions
the matrix of \cite[eq.~(9)]{OS} has eigenvalues $1,2$, and
on their orthogonal complement its Hermitian part has identity
diagonal blocks and off-diagonal blocks $\Re S$ and its transpose
restricted to the zero-sum spaces.

\begin{prop}\label{prop:block}
Suppose $B$ is of simple type and admits a scaling $T_0$
with $\|T_0\|_{\op}=1$. Write $W_0$ for its weight and
$J_n=\one\one^{\mathsf T}$. The dominant scalings are finite
in number, $T_0$ is one of them, and
\begin{equation}\label{eq:block}
 \frac{\perm(B\otimes J_n)}{(an)!}
 = a^{-an}\left\{\sum_{S\ {\rm dominant}}
       \frac{W_S^n}{\sqrt{\det(I+P_a-S^{\mathsf T}S)}}
                   +O_B(|W_0|^n/n)\right\}.
\end{equation}
The root is continued from one along $P_a+t(S-P_a)$,
$0\le t\le1$. If $\|T_0-P_a\|_{\op}<1$, the sum has one term.
\end{prop}

\subsection{Moving all dominant scalings to the same torus}

Let $S=\diag(x)T_0\diag(y)$ be dominant. Put
$R=\Re S$, $\alpha_i=-\log|x_i|$, $\gamma_j=-\log|y_j|$.
Both $R$ and $\diag(e^\alpha)R\diag(e^\gamma)$ are
contractions. For the latter, the same positive rescaling of
$S$ gives $T_0$ up to unitary diagonal factors, and taking the
real part cannot increase its norm.
By the three-lines theorem the function
\[
 f(z)=a^{-1}\one^{\mathsf T}\diag(e^{z\alpha})
                   R\diag(e^{z\gamma})\one
\]
has modulus at most one on $0\le\Re z\le1$.
It is bounded on the strip and satisfies the required estimates
on both boundary lines. But
\[
 f(0)=1,\qquad f'(0)=a^{-1}\log|W_S/W_0|\ge0 .
\]
Thus $f$ is constant. Otherwise the linear term must vanish
and the first nonconstant term would have positive real part
in some direction strictly inside the right half-plane.
Equality on the imaginary axis forces $e^{iu\gamma}$ and
$e^{iu\alpha}$ to be constant vectors for every $u\in\R$,
by \eqref{eq:realgap} and equality in Cauchy. Hence $\alpha$
and $\gamma$ are opposite constants. We may take all $x_i,y_j$
of modulus one. Also $|W_S|=|W_0|$.

\subsection{Laplace integration on that torus}

The case $a=1$ is immediate. For $a\ge2$, extract the coefficient
of $\prod_j y_j^n$ in $\prod_i(T_0 y)_i^n$ and multiply by
$(n!)^a$ to obtain $\perm(T_0\otimes J_n)$. On $y_j=e^{it_j}$
set $t_a=0$ by homogeneity. The coefficient is the integral
against normalized Haar measure on this torus of $G(t)^n$, where
\[
             G(t)=\prod_i(T_0 y)_i\Big/\prod_j y_j .
\]
The geometric mean bound and contractivity give $|G|\le1$.
Equality holds exactly when every output has modulus one.
Then $T_0^*T_0 y=y$ and $x_i=\overline{(T_0y)_i}$ produces
a scaling $S$, with $G(t)=W_S/W_0$. Thus the equality points
are precisely the dominant scalings. If $T_0$ has a strict
gap off the constants, $y$ must itself be constant.

In local coordinates $u$ near such a point, $G(t+u)/G(t)$
is the analogous function with $S$ in place of $T_0$ and
phases $e^{iu_j}$. Its logarithm has no linear term and has
Hessian $-(I-S^{\mathsf T}S)$ restricted to $u_a=0$.
On real $u\perp\one$ the real part of the negative Hessian
has form
\[
          \|u\|^2-\|(\Re S)u\|^2+\|(\Im S)u\|^2 ,
\]
strictly positive off zero by \eqref{eq:realgap}. The form
annihilates constants and thus is also positive on $u_a=0$.
Each maximum of the modulus is isolated, so there are finitely
many by compactness. The complementary integral off fixed small
neighborhoods is exponentially small.

The corresponding principal minor is
$\det(I+P_a-S^{\mathsf T}S)/a$, by the constant null vector.
On scaling coordinates by $\sqrt n$, the Gaussian integral at
a point contributes
\[
 (W_S/W_0)^n(2\pi n)^{-(a-1)/2}
       \frac{\sqrt a}{\sqrt{\det(I+P_a-S^{\mathsf T}S)}}(1+O_B(n^{-1})).
\]
Indeed outside a scaled radius $n^{1/12}$ the local error is
exponentially small in $n^{1/6}$. Inside, the term of order
$n^{-1/2}$ is an odd cubic against the centered Gaussian.
The remaining error is bounded by $C_B n^{-1}(|u|^4+|u|^6)$
times an integrable Gaussian in the scaled variables. The
Gaussian determinant formula follows by continuation from
real positive definite matrices on the domain of positive
Hermitian part. Along the indicated segment both this Gaussian
and the matrix in \cite[eq.~(9)]{OS} stay strictly accretive
on the relevant spaces. The latter determinant is
$2\det(I+P_a-S^{\mathsf T}S)$, so the branches agree after
accounting for the constant directions.

Finally $(n!)^a/(an)!=(2\pi n)^{(a-1)/2}a^{-an-1/2}
(1+O_a(n^{-1}))$. Multiplication by $W_0^n$ returns to $B$.
This proves Proposition~\ref{prop:block}. Its additive error
allows exact cancellation. For the oscillatory family in
\cite[Appendix A]{OS}, with diagonal entries one and
off-diagonal entries $\mathrm i t$, $t>0$, scaling by
$1/(1+\mathrm i t)$ gives a normal contraction with nonconstant
eigenvalue $(1-\mathrm i t)/(1+\mathrm i t)$. In particular
for $t=1$ the normalized
permanent is
$\binom{2n}{n}^{-1}\sum_j(-1)^j\binom nj^2$, zero for odd
$n$ by the middle coefficient of $(1-x^2)^n$. Scaling by
$1/(1+i)$ gives nonconstant eigenvalue $-i$, and changing
both sets of phases by $(1,-1)$ and renormalizing gives the
other saddle, with nonconstant eigenvalue $i$.

\section{When the squared mass grows}\label{sec:corr}

We now allow $F$ to grow. Throughout
Sections~\ref{sec:corr}--\ref{sec:scale}, $A=P+D$ is doubly
stochastic. Put
\[
       M=\max A_{ij},\qquad m=nM,\qquad s\le1-\delta .
\]
Then $m\ge1$, $F^2\le m-1$, $|D_{ij}|\le M$ and all squared
Euclidean line norms of $D$ are at most $M$.
We first give the formula that keeps a growing number of terms.
Recall that $C_r(z)$ sums over \emph{connected} graphs of
excess $r$ in \eqref{eq:excess}. It can be evaluated from
finitely many cores, using geometric series for the paths.

\begin{thm}\label{th:corr}
There are constants $c_\delta,a_\delta>0$ and an absolute
constant $b>0$ such that the following holds if
\begin{equation}\label{eq:smallentry}
                       M\le c_\delta\log^{-6}(en).
\end{equation}
Let $J=\lceil b\log(en)\rceil$ and define
\[
 S(x)=\log Z_D(1/x)+\sum_{r=1}^J C_r(1/x),\qquad
          \psi(x)=\log x-x+1+S(x)/n .
\]
Then $\psi$ has exactly one critical point $x_*$ on
$|x-1|\le a_\delta/\log(en)$ on the real line, and
\begin{equation}\label{eq:laplace}
     \calP(A)=\frac{e^{n\psi(x_*)}}{\sqrt{-\psi''(x_*)}}\,
                           (1+O_\delta(M/n)).
\end{equation}
In particular $x_*=1+O_\delta(M)$ and $\psi''(x_*)=-1+O_\delta(M)$.
\end{thm}

The displacement $x_*-1$ comes from the factors $c_l$ in
\eqref{eq:inj}. A displacement of order $M$ can change the exponent by a
quantity of order $nM^2$, which can diverge.

\subsection{The first two orders in the exponent}

The path kernels of Section~\ref{sec:graphs} have simple sums.
The odd paths from a row vertex to a column vertex have total
kernel $R$, and the even paths of positive length in the two
colors have kernels $H,K$, where
\[
 R=D(I-D^{\mathsf T}D)^{-1},\qquad H=RD^{\mathsf T},\qquad
 K=R^{\mathsf T}D.
\]
Write $u=\diag H$, $v=\diag K$ for their diagonal vectors
and $h=\tr H=\tr K$.
Define
\begin{align}
 B={}&-\tfrac34(\|u\|^2+\|v\|^2)
       +\tfrac13\sum_{i,j}(2R_{ij}^3-H_{ij}^3-K_{ij}^3)\notag\\
    &\quad+u^{\mathsf T}Rv-\tfrac12(u^{\mathsf T}Hu+v^{\mathsf T}Kv).
             \label{eq:B}
\end{align}

\begin{cor}\label{cor:first}
Under \eqref{eq:smallentry},
\begin{equation}\label{eq:correction}
 \log\frac{\calP(A)}{Z_D(1)}
     = B+\frac{h^2+h+2\tr H^2}{2n}
        +O_\delta(n M^3).
\end{equation}
Each of the two displayed corrections is $O_\delta(nM^2)$.
\end{cor}

For bounded $m$, this is the correction of Mejia
\cite[pp.~56--58]{Mej}, \cite[Proposition A.6 and Lemma A.7]{MejLat}.
His contraction matrix has blocks $-H,R,R^{\mathsf T},-K$
in row order, giving $B$. The second term is
$Z_D''(1)/(2nZ_D(1))$, from the Gamma average.
Both terms can already be of order one at $m\asymp\sqrt n$.
The error in \eqref{eq:correction} tends to zero for
$M=o(n^{-1/3})$. When it does not, one may use \eqref{eq:laplace}
directly. Theorem~\ref{th:graph} will follow from
Corollary~\ref{cor:first}.

\subsection{A two-block check}

Take $D=aww^{\mathsf T}$ with $0<a<1$ fixed and $w$ a balanced
sign vector divided by $\sqrt n$. Then $h=a^2/(1-a^2)$, both diagonal vectors have all entries
$h/n$, and the cubic entry sums and the last line of
\eqref{eq:B} vanish. Thus $B=-3h^2/(2n)$.
The term $3h^2/(2n)$ in the other correction cancels it exactly.
This gives, for even $n$,
\[
 \log\left(\frac{\sum_{j=0}^{n/2}\binom{n/2}{j}^2
               (1+a)^{2j}(1-a)^{n-2j}}{\binom{n}{n/2}}\right)
  =-\tfrac12\log(1-a^2)+\frac{a^2}{2n(1-a^2)}+O_a(n^{-2}).
\]
The expression on the left counts permutations according to
the number $j$ of matches within the first sign class.
This calculation illustrates the cancellation at a fixed gap.
The behavior when $a$ approaches one can be different.

\subsection{Three possible cores}

A connected core of excess one has a single vertex of degree
four, or two of degree three. The former has two loops. The
latter has either three parallel edges or one joining edge
and a loop at each end. Here are all the weights, to fix
the signs and multiplicities in \eqref{eq:B}.

At a vertex of degree four there are three pairings of the
four cyclically arranged half-edges, divided by four possible
rotations. Both path lengths are even, giving negative sign
since $(-1)^{v(\Gamma)}=(-1)^{l-1}$. This gives the first
term of \eqref{eq:B}. For two ordered trivalent vertices there
are six pairings with three joining edges and nine with one.
Divide by $3^2$ rotations and by two to forget the order.
For equal colors the joining edges have even length and
the sign is negative. For opposite colors there are two
color choices, all joining edges are odd and the sign is
positive. The two sums give the remaining terms in
\eqref{eq:B}. In particular
\begin{equation}\label{eq:C1}
                  C_1(1)=B,\qquad
             \|C_1\|_{R_0}\ll_\delta mM .
\end{equation}
For the estimate, after extracting the geometric factors as
in \eqref{eq:path}, each kernel has supremum norm $\le M$,
Hilbert--Schmidt norm $\le\sqrt m$ and operator norm $\le1$.
Two loops at one vertex cost $nM^2$. For three parallel
edges use one supremum and two Hilbert--Schmidt norms.
For the two loops joined by an edge, use their Euclidean
norms and the operator norm of the joining kernel, keeping
the sum over its two labels intact. This also gives $nM^2$.
Summing lengths proves \eqref{eq:C1}.

\section{Fixed excess and the use of signs}\label{sec:trees}

For the first few connected terms we can get bounds at a
fixed radius $>1$. A direct summation of the absolute values
of all entries on a path would lose a logarithm at a bridge.
We keep the operator on that path until the two sides have
been summed.

\begin{lem}\label{lem:tree}
For each fixed $r\ge1$ there is a radius $R_{\delta,r}>1$
such that
\[
                     \|C_r\|_{R_{\delta,r}}\ll_{\delta,r} n M^{r+1}.
\]
\end{lem}

\begin{proof}
Fix a connected core and assign lengths $p_f$ to its edges $f$.
Let $\sigma=1-\delta$. The kernel $H_f$ obtained by summing
the internal labels of a path satisfies
\begin{align}
   &\|H_f\|_{\max}\le M\sigma^{(p_f-2)_+},\qquad
                  \|H_f\|_{\op}\le\sigma^{p_f},\label{eq:easy}\\
   &\max\{\text{absolute row and column sums of }H_f\}
                  \le\min\{2,\sqrt m\,\sigma^{p_f-1}\}.\label{eq:line}
\end{align}
Indeed the alternating product equals the corresponding product
of $A,A^{\mathsf T}$ minus $P$. This gives the bound two,
and \eqref{eq:path} with Cauchy gives the rest.

Delete the bridges of the core. Consider a remaining component
with $v$ vertices and $e$ edges. Fix any one label, sum over
all others and use the absolute value of each kernel within
the component. For any spanning tree $T_0$ the resulting sum
is at most
\[
        2^{v-1} M^{e-v+1}\prod_{f\notin T_0}\sigma^{(p_f-2)_+}.
\]
First bound the edges off the tree by the maximum entry, then
sum towards the fixed label. Every edge, including every loop,
can be omitted from some tree. Taking the geometric mean over
one such choice for each edge gives the bound
\begin{equation}\label{eq:piece}
        C_{\delta,r} M^{e-v+1}\exp(-c_{\delta,r}\textstyle\sum_f p_f)
\end{equation}
on this sum. We use here that the core has at most $3r$ edges.
For an isolated vertex the sum is one. Equivalently, for the
measure on the vertex labels with mass the product of absolute
entries divided by $n$, every single-label marginal has density
bounded by \eqref{eq:piece} relative to the uniform law.

Root the tree of components. We sum from its leaves. If a
component has received functions of vertex labels from its
children, take their product with the signed kernels and sum
all labels in this component except the outgoing label.
The resulting function has $L^q$ norm at most \eqref{eq:piece}
times the product of the incoming $L^{q_i}$ norms whenever
$\sum_i1/q_i\le1/q$. Indeed test against an $L^{q'}$ function
at the outgoing label and apply H\"older to the preceding
measure, using normalized counting measure for each norm.
The root can have any choice of outgoing label.

A bridge of length $p$ acts on such a function by matrix
multiplication, with its signs intact. Its $L^q$ operator norm
is at most $2\sigma^{2p/q}$ for $2\le q<\infty$ by interpolation
between \eqref{eq:easy} and \eqref{eq:line}. Choose $1/q$
at each component equal to its subtree size divided by twice
the total number of components. This gives all the required
H\"older inequalities and exponential decay on every bridge.
The final sum costs $n$. The exponents $e-v+1$ add up to
$r+1$ since removing a bridge increases the number of components
by one. We obtain $O_{\delta,r}(n M^{r+1})$ times a product
of geometrically decreasing factors in all path lengths.
Summing with a sufficiently small increase in radius and using
the finite number of cores proves the lemma.
\end{proof}

This proof allows constants depending on $r$. To handle orders
growing with $n$ we next express the connected terms as the
constants in a change of variables.

\section{Integrating the cycles exactly}\label{sec:resolvent}

Remove the factorial correction in \eqref{eq:inj}, writing
\[
               \calB(z)=\sum_{l=0}^n b_l z^l .
\]
We will restore it by Gamma averaging. The main step toward
Theorem~\ref{th:corr} is the following relative estimate
for $\calB$.

\begin{prop}\label{prop:rook}
For $J$ and $M$ as in Theorem~\ref{th:corr} and real
$|z-1|\le c'_\delta/\log(en)$,
\begin{equation}\label{eq:rook}
     \calB(z)=Z_D(z)\exp\left(\sum_{r=1}^J C_r(z)\right)
                              (1+O_\delta(n^{-3})).
\end{equation}
For each fixed $j\ge1$ and $k\ge0$, on the same interval,
\begin{equation}\label{eq:rookder}
     \sum_{r=j}^J |C_r^{(k)}(z)|\ll_{\delta,j,k} n M^{j+1}.
\end{equation}
\end{prop}

The expansion \eqref{eq:series} is formal in $z$.
An estimate for the first $J$ excesses alone would leave the
question of the tail. We prove the error in \eqref{eq:rook}
on the integral itself.

\subsection{The two covariance matrices}

Use a real singular value decomposition
$D=U\diag(s_i)V^{\mathsf T}$, omitting zero modes.
For real $z$ in the interval let $a_i=zs_i<1$.
For independent standard real Gaussian vectors $x,y$ in
the singular coordinates, put
\[
 X=U\diag(\sqrt{a_i/2})(x+\mathrm i y),\qquad
 Y=V\diag(\sqrt{a_i/2})(x-\mathrm i y).
\]
The expectations of $XX^{\mathsf T}$ and $YY^{\mathsf T}$
vanish, and $\EE XY^{\mathsf T}=zD$.
Consequently Wick's formula and \eqref{eq:inj} give
$\calB(z)=\EE\prod_i(1+X_i)\prod_i(1+Y_i)$.
This is the Gaussian representation before Gamma averaging,
as in \cite[\S3.1]{DW}.

Let $f(w)=(1+w)\exp(-w+w^2/2)$. Both $X$ and $Y$ have
coordinate sum zero, and
$\sum_i(X_i^2+Y_i^2)=\sum_i a_i(x_i^2-y_i^2)$.
Integrating the quadratic part by rescaling $x_i,y_i$ gives
\begin{equation}\label{eq:after}
     \frac{\calB(z)}{Z_D(z)}=\EE\prod_{i=1}^{2n} f(W_i),\qquad
         W=B_0 g,\quad g=(x,y).
\end{equation}
Here $B_0 g$ is the concatenation of $X$ and $Y$ with
$x_i$ replaced by $x_i/\sqrt{1+a_i}$ and $y_i$ by
$y_i/\sqrt{1-a_i}$. In particular it has two relevant
covariances $\EE WW^{\mathsf T}$ and $\EE WW^*$, respectively
given by
\begin{equation}\label{eq:twocov}
 C=B_0 B_0^{\mathsf T}=
   \begin{pmatrix}-H(z)& R(z)\\ R(z)^{\mathsf T}&-K(z)\end{pmatrix},
              \qquad K_*=B_0 B_0^* ,
\end{equation}
where $R(z),H(z),K(z)$ are $R,H,K$ of Section~\ref{sec:corr}
with $D$ replaced by $zD$. Thus $C$ sums all the paths between
branch vertices. It will supply the contractions in the
polynomial calculation. The other covariance $K_*$ determines
the size of typical coordinates.

Write $\|\,\cdot\,\|_{\max}$ for the largest modulus of an entry.
The following estimates follow from the singular coordinates
and \eqref{eq:path}:
\begin{align}
 &\|B_0\|_{\op}\ll_\delta1,\qquad
      \|\Re B_0\|_{\op}^2=\max_i\frac{a_i}{1+a_i}
                                      \le\tfrac12-c''_\delta,\label{eq:margin}\\
 &\|C\|_{\max}\ll_\delta M,\qquad
      (K_*)_{ii}\ll_\delta\sqrt M,\qquad
      \max_i\big(\|C_{i\cdot}\|_2+\|(K_*)_{i\cdot}\|_2\big)
                                               \ll_\delta\sqrt M .\label{eq:rowC}
\end{align}
For $D=0$ the assertions are immediate, with the maximum over
no modes interpreted as zero. For example,
$\sum_j U_{ij}^2 s_j^2\le M$ by the squared row bound.
The spectral coefficients of each block of $K_*$ are
$O_\delta(s_j)$, giving the row bound by orthogonality and
the diagonal bound by Cauchy. The same reasoning uses $V$ on
the other side. For $C$ the even paths start at length two,
and the odd paths start with $zD$, giving the entry estimate.

We will use the path expression for $C$ also at complex $z$
with $|z-1|\le 2c'_\delta/\log(en)$. It satisfies
\begin{equation}\label{eq:linesC}
    \|C\|_{\max}\le\mu=C_\delta M,\qquad
    \max_i\sum_j |C_{ij}|\le L=C_\delta\log(en).
\end{equation}
Indeed use \eqref{eq:easy} for the first inequality, and
sum $|z|^p\min(2,\sqrt m\,\sigma^{p-1})$ from \eqref{eq:line}
for the second. Split at a sufficiently large multiple of
$\log(en)$ and take $c'_\delta$ small. We increase the common
constant $C_\delta$ in \eqref{eq:linesC} as necessary and then
keep $\mu,L$ fixed. The matrix $C$ is symmetric even at complex $z$.

\section{Making the exponent constant to high order}\label{sec:transport}

Let $\ell(w)=\log f(w)$ near zero,
$\Phi(w)=\sum_{i=1}^{2n}\ell(w_i)$ and
$\ell(w)=\sum_{d\ge3}(-1)^{d-1} w^d/d$.
Translate the integration variable in \eqref{eq:after} by
$B_0^{\mathsf T}p$, for a vector function $p$ of $w=B_0 g$.
Then $w$ is shifted by $Cp$. The logarithm contributed by the
Gaussian density is $-w^{\mathsf T}p-p^{\mathsf T}Cp/2$.
The Jacobian is $\det(I+p'C)$ by Sylvester's identity, with
$p'_{ij}=\partial p_i/\partial w_j$. We would like the sum of
the three logarithms to be constant. We first solve this as a
polynomial problem. Later we will turn the solution into an
admissible deformation by cutting it off on large coordinates.

There are precedents for both parts of this construction.
L\"uscher \cite[\S\S1--2 and 5]{Lus} constructs perturbative
maps by rooted trees. Lawrence and Yamauchi
\cite[(30)--(32)]{LY} use the linearized Gaussian divergence
equation in a complex change of variables. For coordinate
invariance of Wick expansions see Nguyen \cite[Theorem 1.5]{Ng}.
We give the formal verification here since our change depends
on the expansion variable itself. The quantitative issue is to
control the derivatives and the discarded part of the contour
when the dimension and the expansion order grow together.

\subsection{The recurrence}

Introduce a variable $t$ of weight two, giving the variables
$w_i$ weight one. This $t$ only marks contractions in the
change of variables. Lengths of paths are still marked by $z$
in $C$. Write
\begin{equation}\label{eq:action}
 \mathcal H(p)=
   \Phi(w+Cp)-\tfrac12 p^{\mathsf T}Cp-w^{\mathsf T}p
                      +t\,\tr\log(I+p'C).
\end{equation}
All operations for now are formal, with $p=p(w,t)$ starting
in weight two. In particular the trace of the logarithm
uses the power series at the identity.

For one coordinate with $C=(c)$, the first term to remove is
$w^3/3$. Choosing $p=w^2/3$ cancels it via $-wp$. At the same
weight, the Jacobian adds $2tcw/3$. Thus the full weight two
part of $p$ is
\[
                          p_2=w^2/3+2tc/3 .
\]
At the next weight the remaining expression before choosing $p_3$
is
\[
      -w^4/4+c w^2 p_2-c p_2^2/2-t c^2 (p_2')^2/2.
\]
The same cancellation, descending from degree four to zero
in $w$, leaves $t^2(-3c^2/4+5c^3/6)$. This scalar is the
sum of the three types of contractions in the one-coordinate
calculation.

In general construct $p_{u+1}$, the part of weight $u+1$ in
$p$, successively for $1\le u\le 2J$. Compute the weight $u+2$
part of \eqref{eq:action} using only the earlier parts.
Adding $p_{u+1}$ changes this expression by exactly
\begin{equation}\label{eq:linearop}
               -w^{\mathsf T}p_{u+1}+t\,\tr(p_{u+1}' C).
\end{equation}
Indeed $\Phi$ starts at degree three and $p'$ has positive
weight. No earlier weight changes.
If the current expression contains $t^a S_k(w)$ with
$S_k$ homogeneous of degree $k=u+2-2a>0$, include
$t^a\nabla S_k/k$ in $p_{u+1}$. By Euler's formula the first term
of \eqref{eq:linearop} cancels $t^a S_k$. The second contributes
\[
                 \frac{t^{a+1}}{k}\tr((\nabla^2 S_k) C)
\]
at degree $k-2$, interpreted as zero for $k=1$.
Descending in $k$ leaves only a scalar times $t^{(u+2)/2}$
for $u$ even, and zero for $u$ odd. For the resulting polynomial
$p$ we have
\begin{equation}\label{eq:form}
            \mathcal H(p)=\sum_{r=1}^J c_r^* t^{r+1}
                       +\text{terms of weight at least }2J+3 .
\end{equation}

\subsection{Identification of the constants}

\begin{lem}\label{lem:constants}
The scalars in \eqref{eq:form} are $c_r^*=C_r(z)$.
\end{lem}
\begin{proof}
For real $z$ as in Proposition~\ref{prop:rook}, introduce a
formal variable $h$, set $w=h B_0 g$, $t=h^2$, and consider
\[
              \EE\exp\big(\Phi(h B_0 g)/h^2\big).
\]
Each coefficient integrates a polynomial in the real Gaussian
variables. The formal substitution
\[
           g\longmapsto g+v(g),\qquad
           v(g)=h^{-1}B_0^{\mathsf T}p(h B_0 g,h^2)
\]
with its Jacobian leaves the integral unchanged. To check this,
let $T=g+\theta v(g)$, $D_T$ its derivative matrix, and $F$ the
integrand including the Gaussian density. Then
\[
   \partial_\theta\big(F(T)\det D_T\big)=
          \sum_j\partial_{g_j}
               \left(F(T)\sum_i(\operatorname{adj}D_T)_{ji}v_i\right).
\]
Indeed $\sum_j\partial_{g_j}(\operatorname{adj}D_T)_{ji}=0$
by expanding the minors and pairing terms with interchanged
mixed derivatives. The other terms follow by the chain rule
and the derivative of a determinant. As $v$ starts at order $h$,
the identity applies coefficientwise to polynomials times the
Gaussian density. Integrating gives zero on the right. Setting
$\theta=1$ now replaces $\Phi$ by $\mathcal H(p)$ in the exponent
divided by $h^2$. By \eqref{eq:form}, the logarithm of the
integral through order $2J$ is $\sum_{r=1}^J c_r^* h^{2r}$.

On the original side, Wick pairings contract the variables
$B_0g$ by $C$ without conjugation. A vertex of degree $d\ge3$
has factor $(-1)^{d-1}h^{d-2}/d$. Its coordinate ranges over
the two colors and their labels. The $d$ in the denominator
divides by cyclic rotations, and the factorial from the
exponential forgets the order of vertices. Thus one obtains the
same inverse automorphism weights as in \eqref{eq:maps}, with
a loop having two ends. The signs from the vertices multiply
to $(-1)^v$ for $v$ vertices. A path of length $l$ restores
$l-1$ more vertices, hence has an additional minus sign exactly
for even $l$. This is the sign of the two diagonal blocks in
\eqref{eq:twocov}. The power of $h$ is twice the excess.
Taking the formal logarithm retains the connected graphs, by
the multiset rule of Section~\ref{sec:graphs}.
Their coefficients are $C_r(z)$, proving the result. The identity
extends to the disk of \eqref{eq:linesC} by analyticity.
\end{proof}

\section{How many derivatives are paid for?}\label{sec:count}

Each occurrence of a trace can differentiate many polynomials.
Bounding every derivative separately by the truncation degree
would obscure the range in \eqref{eq:smallentry}. We keep one
factor at the root of each expression to pay for that derivative
if needed.

Write the coefficients of homogeneous polynomials as symmetric
tensors on their input indices. Thus a term of degree $k$ is
$\sum T_{i_1\ldots i_k} w_{i_1}\cdots w_{i_k}$ with ordered
index tuples in the sum. For a vector polynomial include the
output index as one more slot. For such a tensor let
$\|T\|_\#$ fix one slot and its value, sum absolute entries on
all the remaining slots, and take the maximum over the choices.
For a scalar with no indices use its modulus divided by $2n$.
Symmetrizing input slots cannot increase this norm.
Passing from $S_k$ to $\nabla S_k/k$ simply designates one
slot as the output.

\begin{lem}\label{lem:tensors}
Let $N=2J$. There is an absolute $A_1$ such that for
$1\le u\le N$ and integers $0\le 2a\le u+1$,
\begin{align}
       \|[t^a]p_{u+1}\|_\#
          &\le A_1^u L^{u-1}\big((N+1)\mu\big)^a,\label{eq:tensor}\\
       \frac{|C_r(z)|}{2n}
          &\le A_1^{2r} L^{2r-1}\big((N+1)\mu\big)^{r+1}
                                   \quad(1\le r\le J).\label{eq:tensorc}
\end{align}
Here the coefficient in \eqref{eq:tensor} has degree $u+1-2a$
in $w$. The bounds apply on the whole disk of \eqref{eq:linesC}.
\end{lem}

\begin{proof}
Expand each term of the recurrence into an ordered tree of
operations, with three kinds of vertices.
\begin{enumerate}[label=(\roman*)]
\item A term of $\Phi$ of degree $d\ge3$ has a choice of
positions receiving $Cp$ from its children. The other
positions receive $w$. Give this vertex mass $d-2$.
\item A term of $p^{\mathsf T}Cp$ joins two children and has
mass zero.
\item A trace of a product of $j\ge1$ terms $p'C$ has $j$
children, mass zero and contributes one factor $t$.
This includes the second term of \eqref{eq:linearop} during
the descent in degree.
\end{enumerate}
The total mass of a subtree is the sum of its vertex masses.
For a part of $p$ of weight $u+1$ or a scalar remainder of
weight $u+2$, the mass is $u$. Indeed if the children have
weights $v_i+1$, operation (i) gives weight $d+\sum_i v_i$
before the gradient. The other two give weight $2+\sum_i v_i$,
using the $t$ in (iii). Taking the gradient loses one unit.
Every subtree has positive mass. The number of traces is $a$,
with $a=r+1$ for the scalar at $u=2r$.

If there are $b_1$ vertices of type (i), then $b_1\le u$ and
their degrees add up to $u+2b_1\le3u$. The number of binary
vertices of type (ii) is at most $b_1-1$, since only type (i)
can give leaves. The number of traces is at most $u/2+1$.
Hence there are at most $C_0^u$ trees with all choices,
by the up and down encoding of ordered trees, compositions
of the total degree, and subsets of the positions at type (i).
The local scalar coefficients from the series and the quadratic
term are bounded in modulus by one.

A contraction joining two tensors by $C$ costs at most $L$
in the indicated norm. With a slot fixed on one side, sum
the other side with its joining slot fixed and use \eqref{eq:linesC}.
Identifying slots at one vertex of type (i) costs at most one,
by the same summation with a common index. At a trace, cut
one link by the entry bound $\mu$ and sum along the opened
chain. For a closed scalar expression first fix any available
index and sum over it last, at cost $2n$, as allowed in the
norm. This also handles a trace with just one child.
More explicitly, after opening the traces each connected
term is a tree of contractions, with any exposed indices from
a cut summed at the tensor where they occur. All tensor factors
other than the root have an index fixed by the link to their
parent. Symmetrizations are averages of such bounds.
The total number of links using $C$ is $b_1+a-1$.
There is one per child, except at each binary vertex of
type (ii) where there is one for the two children.
Thus the cost of the links is at most $L^{b_1-1}\mu^a$.

Finally let $X$ be the product of the costs of differentiating
the inputs at traces, charging $v+1$ to a child of mass $v$.
Its degree is at most $v+1$. We claim that
\[
                         (u+1)X\le2^u(N+1)^a.
\]
It holds for an initial mass $v$ by $v+1\le2^v$.
For a product, including the addition of mass in (i), use
$1+v+w\le(1+v)(1+w)$. At a trace the factors $v_i+1$
reserved at the children pay for all the differentiations,
and the new $u+1$ is at most $N+1$. This proves the claim
by induction. The gradient divided by $k$ costs nothing
as explained above. Combining the bounds and applying
Lemma~\ref{lem:constants} proves both estimates.
\end{proof}

\begin{proof}[Proof of \eqref{eq:rookder}]
By \eqref{eq:tensorc}, on the larger disk of \eqref{eq:linesC},
\[
           |C_r(z)|\le Cn(C_\delta M\log^3(en))^{r+1}
                      \le Cn(C'_\delta\sqrt M)^{r+1}
\]
by \eqref{eq:smallentry}, with $b$ fixed. On the smaller
disk $k$ derivatives cost at most $C_{\delta,k}\log^k(en)$
by Cauchy's formula. Since $\log(en)\ll_\delta M^{-1/6}$,
summing from any sufficiently large fixed $r_0=r_0(j,k)$ gives
$O_{\delta,j,k}(n M^{j+1})$. For $j\le r<r_0$ use
Lemma~\ref{lem:tree} at its fixed radius. The shrinking disk
lies strictly within these radii for all large $n$. For the
finitely many smaller $n$, the path sums of fixed order and
their derivatives are bounded in terms of $\delta,j,k$ and
the size bound, since $|z|\sigma$ stays below one by a fixed
amount and $M\ge1/n$.
\end{proof}

\section{The deformed Gaussian integral}\label{sec:contour}

We now prove \eqref{eq:rook}. Throughout this section $z$ is
real and in the interval of Proposition~\ref{prop:rook}.
Only the path bounds and estimates of coefficients and their
derivatives need the larger complex disk in $z$. Put $N=2J$ and take the absolute
constant $b$ in Theorem~\ref{th:corr} large enough that
$n2^{-N}\le n^{-5}$. Fix $\gamma>0$ sufficiently small in terms
of $\delta$ and put
\[
                          \epsilon=\gamma/L .
\]
We then choose $c_\delta$ in \eqref{eq:smallentry} sufficiently
small. We may always require $n$ large in terms of these
fixed constants, since $M\ge1/n$.

\subsection{On a polydisk}

For $\|w\|_\infty\le2\epsilon$, $|\zeta|\le2$,
Lemma~\ref{lem:tensors} gives
\begin{equation}\label{eq:polybox}
 \|p\|_\infty\ll\epsilon^2,\qquad
 \|p'\|_{1\to1}+\|p'\|_{\infty\to\infty}\ll\epsilon,\qquad
 \|Cp\|_\infty\ll L\epsilon^2
\end{equation}
at $(\zeta w,\zeta^2)$. Indeed $(N+1)\mu\le\epsilon^2$
by \eqref{eq:smallentry}. Each summand in weight $u+1$
then contributes at most $(4A_1)^u L^{u-1}(4\epsilon)^{u+1}$
to the first bound. For a derivative lose one power of
$4\epsilon$ and pay at most $u+1$ for the choice of slot.
Fixing an input or output slot in the tensor norm gives the
two matrix norms. The sums converge geometrically since
$L\epsilon=\gamma$ is small. This reasoning bounds the operator
norm of $p'$ as well, by interpolation.

It follows that \eqref{eq:action} evaluated at these arguments
is analytic in $\zeta$ and bounded by $O_\delta(n)$ on that
disk. Indeed each argument of $\ell$ is small and
$\|p'C\|_{\op}\ll_\delta\epsilon$ for real $z$.
By Cauchy's estimate, \eqref{eq:form} and
Lemma~\ref{lem:constants} give
\begin{equation}\label{eq:flat}
        \mathcal H(p)(w,1)=\sum_{r=1}^J C_r(z)+O_\delta(n^{-5})
                    \qquad(\|w\|_\infty\le2\epsilon).
\end{equation}
We next show why this uniform estimate on a small polydisk
suffices for a relative approximation, even if the exponential
of the sum is very small.

\subsection{The coordinates outside the disk}

Let $E=\{i:|W_i|\ge\epsilon\}$. There are constants
$\eta,\kappa>0$ depending only on $\delta$ such that
\begin{align}
  U_E&=\sum_{i\in E}\big((1+\eta)(\Re W_i)^2+\kappa |W_i|^2\big),
        \nonumber\\
     \EE e^{(1+\eta)U_E}&\ll_\delta1,\qquad
       \EE\big[\ind_{E\ne\varnothing} e^{U_E}\big]\ll_\delta n^{-4}.
                                                    \label{eq:large}
\end{align}
The margin in \eqref{eq:margin} is important here.

To prove this, recall that a Lipschitz function $F_0(g)$
with Lipschitz constant $a$ satisfies
\[
       \EE e^{t(F_0-\EE F_0)}\le e^{a^2 t^2/2}.
\]
Indeed the covariance identity of Section~\ref{sec:tilt} applied
to $F_0,e^{tF_0}$ bounds the derivative of the centered log
moment generating function by $ta^2$ for $t\ge0$.
Use smooth approximation and truncation, passing to the
limit by the linear growth of $F_0$, and apply the result also
to $-F_0$. Thus for bounded means the expectations of
$e^{b_1 F_0^2}$ are uniformly bounded for bounded $b_1\ge0$
if $2 b_1 a^2$ stays below one by a fixed amount.

For fixed $0<\xi<1/2$ define
\[
       F_1=\|(|\Re W|-\xi\epsilon)_+\|_2,\qquad
       F_2=\|(|W|-\epsilon/2)_+\|_2
\]
with coordinatewise operations. The Lipschitz constants are at
most $\|\Re B_0\|_{\op}$ and $\|B_0\|_{\op}$, respectively.
By \eqref{eq:rowC} and one-dimensional Gaussian tails,
\[
       \EE(F_1^2+F_2^2)+\PP(E\ne\varnothing)
                  \ll_\delta n\,e^{-c_{\delta,\xi}\epsilon^2/\sqrt M}.
\]
This is at most any prescribed fixed negative power of $n$
by taking $c_\delta$ in \eqref{eq:smallentry} sufficiently
small after fixing $\xi,\gamma$. Indeed
$\epsilon^2/\sqrt M\ge c_\delta^{-1/2}\gamma^2\log(en)/C_\delta^2$.
By Young's inequality,
\[
    U_E\le (1+\eta)^2 F_1^2+(4\kappa+C_\eta\xi^2) F_2^2 .
\]
Here $\sum_{i\in E}|W_i|^2\le4 F_2^2$.
Apply H\"older with the first exponent close enough to one
and $\eta$ small enough to use \eqref{eq:margin} on $F_1$.
Then choose $\kappa,\xi$ small enough to use the conjugate
exponent on $F_2$. This proves the first bound in
\eqref{eq:large}. A second application of H\"older using the
tail probability proves the other. In particular $\eta,\kappa$
can be chosen before $\gamma$.

\subsection{The actual change of variables}

Choose a smooth radial cutoff $\chi$ in the plane, with values
in $[0,1]$, equal to one up to radius $\epsilon$ and vanishing
from radius $2\epsilon$ onwards, of gradient $O(1/\epsilon)$.
Set
\[
        \wh W_i=\chi(W_i)W_i,\qquad p_0=p(\wh W,1),\qquad
                       v=B_0^{\mathsf T} p_0.
\]
In \eqref{eq:after} deform the real domain by $g\mapsto g+v$.
The original form with its Gaussian density is entire in the
complexified variables $g$. For fixed $n$, both $v$ and its
derivative along the real axes are bounded. Also
\begin{equation}\label{eq:fgrowth}
              \log|f(w)|\le(\Re w)^2
\end{equation}
by $\log |1+w|^2\le2\Re w+|w|^2$. On the surfaces
$g+\theta v(g)$ for $\|g\|=R$, $0\le\theta\le1$,
the density times the product therefore decays as
$\exp(-c''_\delta R^2+O_n(R+1))$ by \eqref{eq:margin}.
Stokes' theorem on the homotopy of balls and passage to
$R\to\infty$ justify the deformation, with the complex
Jacobian computed by differentiating in the real parameters.

After taking out the original Gaussian density the integrand
becomes
\[
 I(g)=\det(I+v')\,\exp\left(-W^{\mathsf T}p_0
                           -\tfrac12 p_0^{\mathsf T}Cp_0\right)
                        \prod_i f(W_i+(Cp_0)_i).
\]
For $E=\varnothing$ this is exactly $\exp(\mathcal H(p)(W,1))$.
For general $E$ we claim
\begin{equation}\label{eq:comp}
       |I(g)|\le\exp\left(\Re\mathcal H(p)(\wh W,1)+U_E\right).
\end{equation}

First, writing $d_i=(Cp_0)_i$, we have
$|d_i|\ll L\epsilon^2$ by \eqref{eq:polybox}.
For $i\in E$, \eqref{eq:fgrowth} gives
\[
 \log|f(W_i+d_i)|-\Re\ell(\wh W_i+d_i)
     \le(1+\eta)(\Re W_i)^2+
                    O_\eta((L\epsilon)^2\epsilon^2+\epsilon^3).
\]
The change in the linear term costs at most
$C\epsilon\sum_{i\in E}|W_i|^2$, by the bound on $p_0$.
The quadratic term in $p_0$ is unchanged.

For the Jacobian write the real differential of
$w\mapsto\chi(w)w$ as $d_1\dd w+d_2\dd\bar w$, and collect
these coefficients in diagonal matrices $D_1,D_2$.
Their entries are bounded absolutely, with $d_1=1,d_2=0$
off $E$. By Sylvester's identity
\[
        \det(I+v')=\det\big(I+p'(\wh W,1)(D_1 C+D_2\overline{K_*})\big).
\]
The matrices inside this determinant and the one for
$\mathcal H(p)(\wh W,1)$ are within $O_\delta(\epsilon)$
of the identity in operator norm. Their difference has trace
norm $O_\delta(\epsilon\sqrt M\,|E|)$ by \eqref{eq:rowC}
and \eqref{eq:polybox}, summing the Euclidean norms of the
changed rows before multiplication by $p'$. The change of
log modulus costs at most twice this trace norm, by integrating
the logarithmic derivative on the segment.

Now $L\epsilon=\gamma$ is small and $\sqrt M=o(\epsilon)$.
The sum of all error terms fits inside
$\kappa\sum_{i\in E}|W_i|^2$ by choosing $\gamma$ sufficiently
small and using $|W_i|\ge\epsilon$ on $E$.
This proves \eqref{eq:comp}. By \eqref{eq:flat} and
\eqref{eq:large}, the integral on $E\ne\varnothing$ is
$O_\delta(n^{-4})$ in modulus relative to
$\exp(\sum_{r=1}^J C_r(z))$. The rest gives this exponential
times $1+O_\delta(n^{-4})$, proving \eqref{eq:rook}.

\section{Restoring the factorials}\label{sec:scale}

\begin{proof}[Proof of Theorem~\ref{th:corr}]
For $x$ of Gamma law with shape $n+1$ and rate $n$,
$\EE x^{-l}=c_l$ for $0\le l\le n$. Thus
\begin{equation}\label{eq:restore}
           \calP(A)=\frac{n^{n+1}}{n!}
                         \int_0^\infty e^{-nx} x^n\calB(1/x)\dd x.
\end{equation}
Take $a_\delta$ sufficiently small and put $d_n=a_\delta/\log(en)$.
The integral with its prefactor outside $|x-1|\le d_n$
is $O_\delta(\exp(-c_\delta' n/\log^2(en)))$ in absolute value.
Indeed the $l$th term costs at most
\[
     |[z^l]\calP(P+zD)|\,
      \PP\big(|X_l-1|>d_n\big),\qquad
        X_l\sim\operatorname{Gamma}(n+1-l,\text{rate } n).
\]
For $l\le n d_n/2$ the probability is $O(e^{-c n d_n^2})$
by the Gamma moment generating function. For larger $l$,
Cauchy's estimate in Corollary~\ref{cor:disk} supplies a factor
$e^{-c_\delta'' n d_n}$ in the sum of coefficients. In both
cases the cost $\exp(O_\delta(m))$ is absorbed since
$m=O_\delta(n/\log^6(en))$.

On the remaining interval apply \eqref{eq:rook}.
By \eqref{eq:rookder} and \eqref{eq:Z}, $S$ and each of its
first six derivatives are $O_\delta(m)$. Hence
$\psi''(x)=-1+o(1)$ uniformly there, $\psi'(1)=O_\delta(M)$
and $M=o(d_n)$. This proves the assertions about the critical
point and also $n\psi(x_*)=O_\delta(m)$. All terms in $S(x)$
are real on this interval. Approximation \eqref{eq:rook} can
therefore be integrated at the same relative precision.

Put $a=-\psi''(x_*)$, $\psi_j=\psi^{(j)}(x_*)$.
We include the first Laplace correction since $M$ can be as
small as $1/n$. With $I=[1-d_n,1+d_n]$ we have
\[
 \int_I e^{n\psi(x)}\dd x
   =e^{n\psi(x_*)}\sqrt{\frac{2\pi}{na}}\left\{
       1+\frac1n\left(\frac{\psi_4}{8a^2}
                     +\frac{5\psi_3^2}{24a^3}\right)+O_\delta(n^{-2})
                                      \right\}.
\]
For details take $y=\sqrt{na}(x-x_*)$. The part $|y|>\log n$
is negligible to every fixed order by concavity. On
$|y|\le\log n$ expand the exponent through degree five,
with error $O_\delta(y^6/n^2)$. Expand the exponential of
the terms beyond the quadratic through order $n^{-3/2}$.
The error after the Gaussian is removed is
$O_\delta(n^{-2}(1+|y|^{12}))$.
The orders $n^{-1/2}$ and $n^{-3/2}$ are odd, and the
Gaussian moments $3$ and $15$ give the two displayed terms.

Now $a=1+O_\delta(M)$, $\psi_3=2+O_\delta(M)$ and
$\psi_4=-6+O_\delta(M)$. The coefficient of $1/n$ is therefore
$1/12+O_\delta(M)$. Its constant part cancels the term $-1/12$
in the Stirling correction for $n^{n+1}e^{-n}/n!$ in
\eqref{eq:restore}. Since $n^{-2}\le M/n$, this proves
\eqref{eq:laplace}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:first}]
By \eqref{eq:rookder}, \eqref{eq:C1} and direct differentiation
of \eqref{eq:Z},
\begin{align*}
      S(1)&=\log Z_D(1)+B+O_\delta(nM^3),\\
      S'(1)&=-h+O_\delta(nM^2),\\
      S''(1)&=3h+2\tr H^2+O_\delta(nM^2).
\end{align*}
For example the first two derivatives of $\log Z_D(z)$ at
one are $h$ and $h+2\tr H^2$, and $z=1/x$ adds twice the
first derivative in the last line. Thus
$x_*-1=-h/n+O_\delta(M^2)$, and Taylor expansion gives
\[
      n\psi(x_*)=S(1)+h^2/(2n)+O_\delta(nM^3),\qquad
      -\psi''(x_*)=1-(h+2\tr H^2)/n+O_\delta(M^2).
\]
Use $M/n\le M^2\le n M^3$ in the logarithm of
\eqref{eq:laplace}. This proves the formula and the size bounds
since $h+\tr H^2\ll_\delta m$.
\end{proof}

\subsection{Specialization to a regular graph}

\begin{proof}[Proof of Theorem~\ref{th:graph}]
Here $m=n/d$, $M=1/d$. The size bound follows from
\eqref{eq:correction}, and \eqref{eq:laplace} gives the stated
relative error. Now suppose $s=o(1)$ and $d=o(n)$.
Both squared line norms are $1/d-1/n$. The geometric series
defining $H,K$ show uniformly that
\[
             u_i,v_i=(1+o(1))/d,\qquad h\sim n/d .
\]
The factorial contribution is therefore $(1/2+o(1))n/d^2$,
and the two-loop term in \eqref{eq:B} is
$(-3/2+o(1))n/d^2$. The terms involving two loops linked
by a path are $o(n/d^2)$ by the operator norms of $R,H,K$.

Each of $R,H,K$ has maximum entry in modulus $O(1/d)$ by
\eqref{eq:path}. Moreover
\[
       \|H\|_{\HS}^2+\|K\|_{\HS}^2=O(ms^2),\qquad
       \|R-D\|_{\HS}=O(\sqrt m\,s^2).
\]
Hence the cubic sums for $H,K$ are $o(n/d^2)$ and the one
for $R$ differs from that for $D$ by $o(n/d^2)$, using Cauchy
on two factors and the supremum bound on the third.
Counting edges and nonedges gives
$\sum D_{ij}^3=nd(1/d-1/n)^3-(n^2-nd)/n^3\sim n/d^2$.
The parallel edges therefore contribute $(2/3+o(1))n/d^2$.
The error in \eqref{eq:correction} is $o(n/d^2)$ because
$d\to\infty$. Adding $1/2-3/2+2/3$ proves the second assertion.
\end{proof}

\section{Sampling through a noisy channel}\label{sec:channels}

Let $2\le k\le n$. We use the experiment of
Section~\ref{sec:opening} with overlap matrix \eqref{eq:channel}.
There is no restriction on the underlying measurable space.
The densities $f_i$ are bounded by $n$ almost everywhere under
$Q$. Write
\[
    \chi^2(P_{n,k}\|Q_{n,k})=\EE_{Q_{n,k}}
        \left(\frac{\dd P_{n,k}}{\dd Q_{n,k}}-1\right)^2.
\]
Keep $t=k/n$, $\alpha=t^2F^2$, $\rho=ts$ and $V=\log(1+\chi^2)$.
The PSD property means that $s_i$ are now the eigenvalues
of $A$ on $\one^\perp$.

\subsection{Positive coefficients}

Let $a_l=[z^l]\calP(P+zD)$ and $G(z)=\sum_l a_l z^l$.
Then $a_l\ge0$ by \eqref{eq:gauss}, $a_0=1$, $a_1=0$,
and $a_2=n F^2/(2(n-1))$ by \eqref{eq:inj}.
The centered permanent identity for finite marginals
\cite[\S2.5]{HNWe} takes the form
\begin{equation}\label{eq:sample}
              e^V=\sum_{l=0}^k\frac{(k)_l}{(n)_l}a_l
                         \le G(t).
\end{equation}
To verify it, square the density by taking two independent
uniform injections, extended to independent permutations.
Their relative permutation $\pi$ is uniform independently of
the first set of $k$ images $I$. Integrating gives
$\EE\prod_{i\in I}n A_{i,\pi(i)}$. Expand $n A_{ij}=1+nD_{ij}$.
Any fixed $l$ indices belong to $I$ with probability
$(k)_l/(n)_l$, giving the equality and hence the inequality.
In particular,
\begin{equation}\label{eq:pairlower}
             e^V-1\ge \frac{k(k-1)}{2(n-1)^2}F^2 .
\end{equation}

\subsection{The logarithm when $\rho$ is small}

We prove \eqref{eq:logmarg} uniformly, even when $\alpha$ is
large. Theorem~\ref{th:spec} gives
\begin{equation}\label{eq:weakG}
       \log G(u)=a_2 u^2+O(\alpha\rho)
                        \qquad(0\le u\le et)
\end{equation}
for sufficiently small $\rho$, since $u^3T\le e^3\alpha\rho$.
We must account for the difference between $t^l$ and the
weights in \eqref{eq:sample}. Write
\[
     r_l=t^{-l}(k)_l/(n)_l \quad(l\le k),\qquad r_l=0\quad(l>k).
\]
Then $0\le1-r_l\le l(l-1)/(2k)$ by the union bound for a
collision in $l$ draws from $k$ objects. Also
$r_l\ge e^{-C l^2/k}$ for $l\le k/2$, by the product formula.
The useful relation between the two scales is
\begin{equation}\label{eq:alphak}
                        \alpha/k\le t s^2\le\rho.
\end{equation}

For $\alpha\le1$, positivity and \eqref{eq:weakG} at $2t$ give
\[
       \sum_{l\ge3} l^2 a_l t^l
           \ll G(2t)-1-4a_2t^2\ll\alpha\rho+\alpha^2 .
\]
The loss for these degrees in \eqref{eq:sample} is therefore
$O(\alpha\rho)$ by \eqref{eq:alphak}. The loss at degree two is
$(1-r_2)a_2 t^2=O(\alpha/k)$. Passing to logarithms changes this
last loss by $O(\alpha^2/k)$, since both sums lie between one
and $1+O(\alpha)$, and the error from the other degrees is still
$O(\alpha\rho)$. Thus $V=r_2 a_2t^2+O(\alpha\rho)$.

If $\alpha>1$, put mass $a_l t^l/G(t)$ at $l$.
By \eqref{eq:weakG} the exponential moment at one is
$\le e^{C\alpha}$. Summing the tail bound
$\min(1,\exp(C\alpha-l))$ shows that $\EE l^2\ll\alpha^2$.
The probability of $l>k/2$ is $O(\alpha^2/k^2)$, small by
\eqref{eq:alphak}. Jensen conditional on $l\le k/2$ applied
to $e^{-C l^2/k}$ shows that $-\log\EE r_l\ll\alpha^2/k$.
Since $(1-r_2)a_2t^2=O(\alpha/k)$, the same conclusion follows.
Finally $r_2a_2 t^2=k(k-1)F^2/(2(n-1)^2)\asymp\alpha$ for
$2\le k\le n$, proving \eqref{eq:logmarg}.

Two consequences will be useful. First,
\begin{equation}\label{eq:generalV}
        V\gg\alpha\quad\text{for all lists},\qquad
        V\asymp\alpha\quad(t\le1/2).
\end{equation}
For the first assertion, when $t$ exceeds a small absolute
constant project onto $\lfloor c n\rfloor$ observations for
smaller fixed $c>0$. This can only decrease the second moment,
by conditional Jensen. Use \eqref{eq:pairlower} for bounded
$n$. The second assertion follows from \eqref{eq:coarse}
applied to $tD$ in \eqref{eq:sample}.
Second, $V\to0$ if and only if $\alpha\to0$ since
$\rho^2\le\alpha$. In particular the same small parameter
that occurs in the second degree term suffices. The estimates
of \cite[Corollaries 1.3 and 1.5]{HNWe} already give control
in the vanishing regime. Formula \eqref{eq:logmarg} also applies
to unbounded $V$ and keeps the factor $k(k-1)$ for fixed $k$.

\section{Two tests and a converse}\label{sec:testing}

The likelihood ratio is a sum over injections. For the first
threshold we only need a statistic of pairs of observations.
An order-two projection also appears for Gaussian scales in
Dewasurendra \cite[\S5]{Dew}, who explicitly distinguishes the
chi-square lower bound from a testing converse in \S5.1.
The additional step here is a variance estimate under sampling
without replacement.

\subsection{The pair statistic}

Set
\[
 K(y,z)=\frac1n\sum_i(f_i(y)-1)(f_i(z)-1),\qquad
 W=\sum_{1\le a<b\le k}K(Y_a,Y_b).
\]
Both marginals of $K$ under $Q$ vanish and
$\int K^2\,\dd Q\,\dd Q=F^2$ by \eqref{eq:channel}.
Consequently $W$ has mean zero and variance $\binom k2 F^2$
under $Q_{n,k}$. The matrix of pair means is
\[
       H_{ij}=\int K\,\dd P_i\,\dd P_j=n(D^2)_{ij}.
\]
Indeed $\int(f_l-1)\dd P_i=nD_{il}$. Since $H$ has zero line
sums and trace $n F^2$,
\begin{equation}\label{eq:pairmom}
     \EE_{P_{n,k}}W=-\binom k2\frac{F^2}{n-1},
       \qquad \Var_{P_{n,k}} W\ll k^2 F^2 .
\end{equation}

To prove the variance bound, first the second moment for one
pair is at most $n F^2/(n-1)$ by removing the distinctness
constraint on its two labels in the nonnegative integral.
For pairs with a common index put $h_j(y)=\int K(y,z)\dd P_j(z)$.
Condition on label $i$ and output $y$ at the common index.
The conditional mean of the product is
\[
        \frac{h_i(y)^2-\sum_{j\ne i}h_j(y)^2}{(n-1)(n-2)},
\]
since $\sum_j h_j=0$. By Jensen,
\[
   \frac1n\sum_i\int h_i^2\dd P_i
            \le\sum_i\int h_i^2\dd Q\le n F^2 .
\]
Thus the covariance is bounded above by $O(F^2/n)$.
For two disjoint pairs the mean product is
\begin{equation}\label{eq:four}
       \frac{(\tr H)^2+2\tr H^2-6\sum_i H_{ii}^2}{(n)_4}.
\end{equation}
Indeed sum $H_{ij}H_{lm}$ over four distinct labels by the
partition identity of Section~\ref{sec:graphs}. The zero line
sums kill all singletons, leaving the three pairings and one
block of size four.
Since $\tr H^2\le n^2 F^2$, subtracting $F^4/(n-1)^2$
bounds the covariance above by
$O(F^2/n^2+F^4/n^3)=O(F^2/n^2)$.
The last two computations are needed only for $n\ge3$ and
$n\ge4$ respectively. There are $O(k^j)$ choices using $j$
indices, proving \eqref{eq:pairmom}.

For any two laws $P',Q'$ and statistic with mean difference $b$,
Cauchy against $P'+Q'$ after centering midway between the means
gives
\[
       \|P'-Q'\|_{\rm TV}\ge
       \frac{b^2}{b^2+2(\Var_{P'}W+\Var_{Q'}W)}
\]
when the denominator is positive. Here we used
$\int(\dd P'-\dd Q')^2/(\dd P'+\dd Q')\le2\|P'-Q'\|_{\rm TV}$.
It follows from \eqref{eq:pairmom} that
\begin{equation}\label{eq:TV}
                          \tau\ge\frac{\alpha}{\alpha+C}.
\end{equation}
This inequality also holds if $F=0$. With
$\tau\le\frac12\sqrt{e^V-1}$ it proves the first line of
Theorem~\ref{th:testing}, and yields separation if
$\alpha\to\infty$.

\subsection{A nearly deterministic direction}

Suppose $g\to0$ in Theorem~\ref{th:testing}. Minimizers $v$
satisfy $t\to1$, $v^{\mathsf T}Av\to1$ and $\|v\|_\infty\to0$.
Consider
\[
          Z=\sum_{a\le k}z(Y_a),\qquad z(y)=n^{-1}\sum_i v_i f_i(y).
\]
Under $Q_{n,k}$, $Z$ has mean zero and variance
$t\,v^{\mathsf T}Av\to1$. Since $|z|\le\|v\|_\infty$,
the Lindeberg central limit theorem gives a standard normal
limit. Under $P_{n,k}$ the mean is still zero and the variance is
\[
             t\left(v^{\mathsf T}Av-\frac{k-1}{n-1}\|Av\|^2\right)
                    \longrightarrow0 .
\]
Indeed $\int z\,\dd P_i=(Av)_i$, so the cross terms follow by
sampling without replacement from a centered vector. Testing
$|Z|\le\epsilon$ and then sending $\epsilon$ to zero proves
$\tau\to1$. Together with \eqref{eq:TV}, this gives the same
conclusion whenever $\alpha+1/g\to\infty$, by subsequences.

\subsection{When a nearly singular direction is localized}

To bound $V$ in the remaining case we prove a little more.
The extra radius will give geometric control of all the
higher degree terms in \eqref{eq:sample}.

\begin{lem}\label{lem:radius}
If $\alpha\le B$ and $g\ge b>0$, then for some $\eta_b>0$
\[
              e^V\le G(t)\le G((1+\eta_b)t)\le C_{b,B}.
\]
\end{lem}
\begin{proof}
The first two inequalities follow from \eqref{eq:sample}
and positivity. Apply the argument giving \eqref{eq:preserve}
to $(1+\eta)tD$, $0<\eta<1$, separating the large directions
of $tD$ \emph{before} multiplication by $1+\eta$.
Lemma~\ref{lem:small} still applies since the small covariance
has norm at most $2\beta$. We only use positive semidefiniteness
of the enlarged matrix, even if some entries become negative.
The number of directions of eigenvalue $>\beta$ is
$\le B/\beta^2$ and all factors outside the integral, apart
from $n^{-1/2}$, are bounded. We may take $0<b\le1$.
In the notation of that integral write
\[
           h=z_0\one/\sqrt n+w+u
\]
in orthonormal coordinates, with $w$ in the eigenspaces of
$tD$ of eigenvalue $>1-b/2$, and $u$ in the remaining
nonconstant directions of eigenvalue $>\beta$.
By the definition of $g$, every such real $w$ satisfies
$\|w\|_\infty^2\ge(b/2)\|w\|^2$.
The complex version with $b/4$ follows by taking the larger
of the real and imaginary parts in Euclidean norm. Hence
\[
       \|w\|^2\ll_b L(h)+1+|z_0|^2/n+\|u\|^2
                \ll L(h)+1+\|u\|^2 ,
\]
using $|z_0|^2\le\|h\|^2\le2n+2L(h)$.
For $\eta$ small enough in terms of $b$, the residual Gaussian
precisions are at least $b/4$ on $u$ and at least $-\eta$ on $w$.
By the displayed inequality we can absorb $\eta\|w\|^2$ in a
fraction of the $L(h)$ and $\|u\|^2$ penalties up to a bounded
constant, with enough left to pay a further $c_b\|w\|^2$.
Using
$L(h)\ge(\|h\|-\sqrt n)^2$ gives the integrable upper bound,
including the prefactors,
\[
   C_{b,B}\,n^{-1/2}
    \exp\left(-c_b(\|w\|^2+\|u\|^2)-c'(\|h\|-\sqrt n)^2\right).
\]
With $u,w$ fixed the integral in $z_0$ is $O(\sqrt n)$,
by the radial substitution
$R=(|z_0|^2+\|w\|^2+\|u\|^2)^{1/2}$. All other integrals
are bounded. This proves the assertion.
\end{proof}

Finally $\tau\to1$ implies $V\to\infty$, by Cauchy applied
to events with $P_{n,k}$ probability tending to one and
$Q_{n,k}$ probability tending to zero. The boundedness just
proved gives the remaining direction by contraposition on
subsequences. This completes Theorem~\ref{th:testing}.

\section{Relative entropy and a regularized determinant}\label{sec:entropy}

For two laws $P',Q'$ with density $L=\dd P'/\dd Q'$ put
$\KL(P'\|Q')=\int L\log L\,\dd Q'$ with $0\log0=0$.
Write $I_k=\KL(P_{n,k}\|Q_{n,k})$. The second moment is a
function of the overlap matrix. Relative entropy can depend on
more of the law. How much can the two logarithmic quantities
differ?

\begin{thm}\label{th:entropy}
For every list and every $2\le k\le n$,
\begin{equation}\label{eq:both}
 \frac{k(k-1)F^2}{4(n-1)^2}
     \le\binom k2 I_2\le I_k\le V\le I_k+C\alpha .
\end{equation}
In particular $I_k\asymp V$, with absolute constants.

There is a common approximation which keeps the leading term
even as a gap closes. Take the $r$ orthonormal eigenvectors
of $D$ with $t\lambda_i>\beta$ as the columns of $U$, with
$\beta$ as in Lemma~\ref{lem:small} and
$\Lambda=\diag(\lambda_i)_{i\le r}$. Set
\[
  p_i=\frac1n+\|U_{i\cdot}\|^2,\qquad
  H_0=U^{\mathsf T}\diag(p_i)U,\qquad H=I-t^2\Lambda^2+H_0 .
\]
Then
\begin{equation}\label{eq:common}
       I_k=-\tfrac12\log\det H+O(\alpha),\qquad
       V=-\tfrac12\log\det H+O(\alpha)
\end{equation}
with determinant one for $r=0$.
\end{thm}

The role of $H_0$ is to insert more noise in directions
carried by a few labels. On the permanent side we can pay
for it out of the loss in the arithmetic--geometric mean
inequality. On the entropy side we can add exactly this
noise to a test statistic.

\subsection{Information in the pairs}

The first marginal is $Q$. At each subsequent step $j$ the
increment of relative entropy is
\[
    I_j-I_{j-1}=\KL(P_{n,j}\|P_{n,j-1}\otimes Q).
\]
This follows by factoring densities, with no need for regular
conditional distributions. Use the pair density
\[
       L(y,z)=1-\frac{K(y,z)}{n-1}
            =\frac{\dd P_{n,2}}{\dd Q_{n,2}}(y,z),
\]
obtained by removing equal labels from the independent pair.
Under $P_{n,j-1}\otimes Q$ the product
$W=\prod_{a<j} L(Y_a,Y_j)$ has expectation at most one.
To see why, fix the last output $y$. The $n$ numbers
$m_i=\int L(z,y)\dd P_i(z)$ are nonnegative with mean one
for $Q$-almost every $y$. Integrating the other observations
averages a product of $j-1$ distinct entries of this list.
Maclaurin's inequality bounds the average by one.

Here is a short verification. Let $M_l$ sum all ordered
products of $l$ distinct entries, with $M_0=1$. Let $b_i$
be the same sum with entry $i$ excluded. Then
$\sum_i b_i=(n-l)M_l$, and $m_i\ge m_j$ implies $b_i\le b_j$
by comparing the terms that use just one of $i,j$.
Summing $(m_i-m_j)(b_i-b_j)\le0$ gives
$M_{l+1}=\sum_i m_i b_i\le(n-l)M_l$. Iterate.

Relative entropy against a probability dominates the mean
logarithm of any nonnegative function with integral at most
one under that probability, by Jensen's inequality. Each pair
under $P_{n,j}$ has law $P_{n,2}$. Thus
\[
            I_j-I_{j-1}\ge\EE_{P_{n,j}}\log W=(j-1)I_2 .
\]
Zeros of the pair density have zero mass for that pair and
$L\log L$ is bounded. To estimate $I_2$ put $x=K/(n-1)$.
We have $-1\le x\le1$ and
\[
    (1-x)\log(1-x)=-x+\sum_{l\ge2}\frac{x^l}{l(l-1)}
\]
with uniform absolute convergence. Under $Q_{n,2}$ the first
moment of $K$ is zero and every higher moment is nonnegative.
Indeed $K(y,z)$ is an inner product and its $l$th moment is the
squared norm of the mean of the corresponding tensor power.
The second moment is $F^2$. Summing the increments proves the
lower bounds in \eqref{eq:both}. The bound $I_k\le V$ is Jensen
under $P_{n,k}$.

For an urn with $m$ observed colors, $F^2=m-1$ and
\eqref{eq:both} gives $I_k\ge k(k-1)(m-1)/(4(n-1)^2)$.
This is Stam's inequality \cite{Stam} as given in \cite[(7)]{JGK}.
The counts are sufficient because the order given the counts
is uniform under both laws. See also \cite[(6)--(10) and Theorem 1.1]{JGK}
for earlier comparisons and a bound depending on the color
sizes. In our setting \eqref{eq:logmarg} gives, for $F>0$,
\[
               \tfrac12-o(1)\le I_k/V\le1
                         \qquad(k/n\to0).
\]
Both endpoints occur already for $k=2$. Two equal colors give
$L=1\pm1/(n-1)$ with equal probabilities. Exact labels give
conditioning on distinctness, hence $I_k=V$.

\subsection{The cost of regularization}

If $r=0$, \eqref{eq:coarse} and \eqref{eq:sample} give
$V\ll\alpha$. Otherwise $t\ge\beta$ and $1+r\ll\alpha$.
In \eqref{eq:preserve} for $tD$ write
$U_0=(\one/\sqrt n,U)$. Since $p_i$ are the squared row
norms of $U_0$, they are in $[1/n,1]$ and sum to $1+r$. Thus
\[
          \sum_i p_i |(U_0z)_i|^2\le2(1+r)+2 L(U_0z),
\]
where $L$ here is the annular loss of Section~\ref{sec:annuli}.
With half this loss we can insert a precision
$c_1 U_0^{\mathsf T}\diag(p_i)U_0$ for an absolute $c_1>0$,
at cost $\exp(O(r))$. The original precision vanishes on the
constant mode and is at least $(I-t^2\Lambda^2)/2$ on the rest.
The new total precision therefore has determinant at least
$c_2^{r+1}\det H/n$. Indeed its nonconstant principal block
dominates $c_2 H$ and the Schur complement on the constant
mode is at least $c_1/n$ since the whole matrix dominates
$(c_1/n)I$. Apply Lemma~\ref{lem:annuli}. The factor $\sqrt n$
cancels the prefactor in \eqref{eq:preserve}, and the other
factors outside the integral cost $\exp(O(\alpha))$. Thus
$V\le-\frac12\log\det H+O(\alpha)$.

\subsection{Drawing fresh labels from the posterior}

For a matching lower bound on $I_k$, assign to each observation
$y$ a fresh label $J$ with probabilities $f_i(y)/n$, independently
given the observations. Under $Q_{n,k}$ these labels are independent
uniform. Under $P_{n,k}$ the original labels are sampled without
replacement, then passed independently through the transition
matrix $A$. Write $u_i=U_{i\cdot}$. Then
\[
 Z=\sum_{a=1}^k u_{J_a}^{\mathsf T},\qquad
 \Cov_{P_{n,k}} Z=t\left(I-\frac{k-1}{n-1}\Lambda^2\right)
                          \preceq I-t^2\Lambda^2 .
\]
Indeed both laws center $Z$. Given the original label $i$,
the conditional mean of one row is $u_i\Lambda$, and two
distinct uniform indices give cross covariance
$-\Lambda^2/(n(n-1))$. Use $(k-1)/(n-1)\ge(k/n)^2$ for
$n\ge k\ge2$. Add independent Gaussian noise of covariance
$H_0$ to $Z$. This gives covariance at most $H$ under $P_{n,k}$.

We claim the smoothed density under $Q_{n,k}$ is bounded by
$C^r$. Its characteristic function at $x\in\R^r$ is
\[
    v^k\exp(-x^{\mathsf T}H_0x/2),
                 \qquad v=\frac1n\sum_i e^{\mathrm i u_i x}.
\]
For the absolute value use
\[
 |v|^k\le C\sqrt n\int_{-\pi}^\pi
       \exp\left(-t\sum_i(1-\cos(u_ix+\theta))\right)\dd\theta .
\]
The case $v=0$ is immediate. In an arc of length $1/\sqrt n$ about a phase aligning $v$
with the positive axis, the integrand is at least
$e^{-k(1-|v|)-1}$, which proves the bound. For Fourier inversion
use $(u_ix)^2\ge(u_ix+\theta)^2/2-\theta^2$ in the smoothing
factor, at cost $e^{O(r+1)}$. Write $y=(\sqrt n\theta,x)$
and extend to all $\R^{r+1}$. Write the rows of $U_0$ as
$\sqrt{p_i}v_i$. The rows $v_i$ have norm one and
$\sum_i p_i v_i^{\mathsf T}v_i=I$. Thus the geometric
Brascamp--Lieb inequality \cite[Proposition 2.8]{BCCT} gives
\[
 \int_{\R^{r+1}}\prod_i g_i(v_i y)^{p_i}\dd y
    \le \prod_i\left(\int_\R g_i(u)\dd u\right)^{p_i},
 \quad
 g_i(u)=\exp\left(-\frac t{p_i}(1-\cos(\sqrt{p_i}u))
                                      -\frac{p_i u^2}{4}\right).
\]
The left side bounds our inversion integral up to $C^{r+1}$.
On each period centered at $2\pi j/\sqrt{p_i}$ the cosine
term gives Gaussian decay in the distance to the center,
since $t\ge\beta$. The smoothing factor gives $O(e^{-c j^2})$.
Thus each integral on the right is $O(1)$, proving the claim.

By data processing, $I_k$ dominates the divergence of the
smoothed laws. Under $P_{n,k}$ the differential entropy is at
most $\tfrac12\log\det H+O(r)$ by maximality of the Gaussian.
The density bound for the reference law now gives
$I_k\ge-\frac12\log\det H-O(r)$. This proves \eqref{eq:common}
and finishes the proof of Theorem~\ref{th:entropy}.

\subsection{An urn with unequal color sizes}

For $m\ge2$ colors of sizes $b_1\ge\cdots\ge b_m\ge1$, the
matrix $A$ consists of constant diagonal blocks $P_{b_i}$.
Suppose $t\ge1/2$, taking $\beta<1/2$. The projection $U_0
U_0^{\mathsf T}$ is $A$. In the orthonormal basis of normalized
color indicators, $H$ is the compression of the diagonal matrix
with entries $a_i=1-t^2+1/b_i$ to the orthogonal complement
of $(\sqrt{b_i/n})_{i=1}^m$. By the cofactor formula,
\[
        \det H=\left(\prod_{i=1}^m a_i\right)
                          \sum_{i=1}^m\frac{b_i}{n a_i}.
\]
The sum lies between $1/(ma_1)$ and $1/a_1$. Hence both
$I_k$ and $V$ are
\[
     \frac12\sum_{i=2}^m\log\left(1+\min\{b_i,n/(n-k)\}\right)
                                                      +O(m),
\]
with $n/(n-k)=\infty$ at $k=n$. For all $2\le k\le n$,
the order of each quantity is $t^2$ times this sum of logarithms,
by \eqref{eq:both} and \eqref{eq:generalV}. Indeed for $t\ge1/2$,
$I_k\gg m-1$ absorbs the additive error. For $t\le1/2$ each
logarithm lies between $\log 2$ and $\log 3$. It is the sizes
after the largest that appear in the formula.

\section{Uniform bounds over a family of laws}\label{sec:diameters}

Let $\calF$ be a family of probability laws. We now vary the
list of $n$ laws in $\calF$, with repetitions allowed.
Use the R\'enyi partition diameters of Liang and Han
\cite[Definition 1.2]{LH}. Write
\[
  \Delta(P',Q')=-2\log\int\sqrt{\dd P'\dd Q'},\qquad
  D_j=\inf_{\calF=\bigsqcup_{i=1}^j\calF_i}
               \max_{i\le j}\sup_{P',Q'\in\calF_i}\Delta(P',Q'),
\]
where empty parts contribute zero. The integral of the
geometric mean of densities is the affinity, independent of
the dominating measure. All logarithms are natural.

It is convenient to allow arbitrary positive prior masses
$p_i$ of sum one on a finite family $P_i$. In this section and
the next, use the weighted overlap
\[
 A_{ij}=\sqrt{p_i p_j}\int\frac{\dd P_i\,\dd P_j}{\dd P_*},
 \qquad P_*=\sum_i p_iP_i,\qquad L=I-A .
\]
The quotient denotes the product of the two densities relative
to $P_*$ integrated against $P_*$. The eigenvector for eigenvalue
one is $\sqrt p$. With rational masses, repeating according to
these proportions gives the same nonzero eigenvalues in the
uniform overlap matrix, by using the orthonormal basis of
normalized group indicators. Write
$1=\lambda_1\ge\lambda_2\ge\cdots\ge0$ for the eigenvalues
and $\calC=\sup(\tr A-1)$ over finite priors.
This finite-prior quantity is bounded by the chi-square channel
capacity in \cite{LH}, since $\tr A-1=\sum_i p_i\chi^2(P_i\|P_*)$.

\subsection{A direct bound for every gap}

If label $I$ has prior $p$ and observation $Y$ has law $P_I$
conditionally on $I$, then
\begin{equation}\label{eq:condvar}
       \langle x,Lx\rangle
          =\EE\Var(x_I/\sqrt{p_I}\mid Y)\qquad(x\in\R^n).
\end{equation}
In particular $0\le A\le I$. Revealing the group of $I$
in addition to $Y$ can only reduce the mean conditional variance.

\begin{lem}\label{lem:gap}
For every finite prior and every $1\le j<n$,
\[
                           1-\lambda_{j+1}\ge e^{-D_j}.
\]
\end{lem}
\begin{proof}
Use a partition with diameters at most $d$.
Within one group, write $q_i$ for the conditional prior and $B$
for its overlap. Cauchy applied using that group's mixture gives
$B_{il}\ge \sqrt{q_iq_l}e^{-d}$.
Since $B\sqrt q=\sqrt q$, the difference formula gives
\[
 \langle x,(I-B)x\rangle=
 \frac12\sum_{i,l}B_{il}\sqrt{q_iq_l}
      \left(\frac{x_i}{\sqrt{q_i}}-\frac{x_l}{\sqrt{q_l}}\right)^2
       \ge e^{-d}(\|x\|^2-\langle x,\sqrt q\rangle^2).
\]
Upon revealing the group in \eqref{eq:condvar} the group
probabilities cancel the normalization factors. Thus $L$ dominates
the orthogonal sum of these within-group forms. The subspace
orthogonal to their group constants has codimension at most $j$.
Use the minimax principle and take the infimum in $d$.
\end{proof}

This avoids the higher order Cheeger step of
\cite[Lemma 2.1]{LH}. It also retains the index $j+1$.
In the uniform case, apply \eqref{eq:coarse} to $tD$ in
\eqref{eq:sample}. The factors with $t\lambda_i<1/2$
cost $O(\alpha)$ in the logarithm. If $q$ nonconstant values
satisfy $t\lambda_i\ge1/2$, then
\begin{align}
 V&\le C\alpha+\frac12\sum_{j=1}^q
     \min\left\{D_j,\log\frac{1}{1-t^2},
                         \log\frac{n}{1+\alpha}\right\},
                                      \label{eq:cap}\\
 q&\le\min(4\alpha,2\calC,n-1).\nonumber
\end{align}
The middle logarithm is infinite at $t=1$.

In particular if $\calC<\infty$ and $b=\lfloor\calC\rfloor+1$,
\begin{equation}\label{eq:nolog}
        V\ll\min\left(n,\sum_{j=1}^b\min\{D_j,\log n\}\right).
\end{equation}
Indeed the sum in \eqref{eq:cap} needs at most $2b$ terms,
and the summands decrease. Of the squares in $F^2$, the first
$b$ are individually bounded by $C\min(D_j,\log n)$.
If any remain they sum to at most
$\calC\,\lambda_{b+1}\le\calC\min(1,D_b)$.
The bound by $n$ follows also from $\perm(P+tD)\le1$.
The same estimate holds for the supremum over lists of
length at most $n$. In comparison with \cite[Theorems 1.3
and 1.7]{LH} it removes the extra iterated logarithm discussed
in their Section~4.

\subsection{A spectral description of the supremum}

For a finite prior let $\Phi(A)=\sum_{i\ge2}-\log(1-\lambda_i^2)$,
possibly infinite. Then
\begin{equation}\label{eq:envelope}
 \frac12\sup_A\Phi(A)\ \le\ \sup_{n,\ {\rm lists}}V_{n,n}
       \ \le\ \frac12\sup_A\Phi(A)+C\sup_A\sum_{i\ge2}\lambda_i^2
       \ \le\ C'\sup_A\Phi(A),
\end{equation}
where $V_{n,k}$ denotes $V$ for the indicated list and sample size.
The upper bound follows from \eqref{eq:coarse}. The lower bound
is the repetition argument of \cite[Theorem 1.5]{LH}. We give
the details since the actual limit will be useful.

For fixed rational masses write $A_0$ for the corresponding
uniform list matrix of size $a$. Repeat the whole list $b$ times.
Up to permutation its overlap matrix is $A_0\otimes P_b$.
For $\lambda_2<1$, Theorem~\ref{th:third} gives
\[
              \calP(A_0\otimes P_b)
                       =e^{\Phi(A)/2}(1+O_{A_0}(1/b)).
\]
The limiting equality asked for in \cite[Remark 2.7]{LH}
for strictly positive symmetric doubly stochastic matrices
also follows from \cite[Theorem 2.1]{OS}. Here zeros are allowed
and the error follows directly since $ab$ times each entry
is bounded as $b$ grows. If $\lambda_2=1$, the difference
formula in Lemma~\ref{lem:gap} shows that the support splits
into at least two components. Apply the limit on each connected
component, with the size one case immediate. Stirling's formula
for the ratio of normalizations then gives growth of order
$b^{(r-1)/2}$ for $r$ components. General finite priors follow
by rational approximation, since the entries vary continuously
at positive masses by dominated convergence.

\subsection{Why a maximum cannot replace the sum in general}

The second logarithmic loss discussed in \cite[\S4]{LH}
concerns families with $D_j$ proportional to $1/j$ over a
long range. Although this loss disappears for the Gaussian
families below, there is no general replacement of the sum
in \eqref{eq:nolog} by a maximum of $jD_j$, even with an
additional term of order $\calC$.

\begin{prop}\label{prop:harmonic}
For $R=2^a$, $a\ge1$, there is a family of $R+1$
probability laws with $\calC\asymp R$, $D_j\asymp R/j$
for $1\le j\le R$ and
$\sup_{n,\ {\rm lists}} V_{n,n}\asymp R\log R$.
\end{prop}
\begin{proof}
Order the integers of $[0,R]$ by listing the endpoints first,
then inserting all midpoints, then the midpoints of the halves,
and so on. Let $x_i$ be the $i$th point.
For each pair $i\ne j$ assign mass $\eps e^{-|x_i-x_j|}$
under both $P_i$ and $P_j$ to a symbol specific to that
unordered pair. Place the remaining mass of each law on a
private symbol. Take $\eps>0$ a sufficiently small fixed
constant, so that the private masses exceed $1/2$.
Then $\Delta(P_i,P_j)=2(|x_i-x_j|+\log(1/\eps))$.
Partitioning into intervals of nearly equal cardinality and
using the diameter of any set of $l$ integers gives the two
bounds on $D_j$. The private masses give the capacity lower
bound by the trace, and rank gives the upper bound.

Take $p_i$ proportional to $2^{-4Ri}$. For $i\ge2$ let
$d_i$ be the distance to the closest preceding point. Then
\[
           L_{ii}=\eps\sum_{j\ne i}e^{-|x_i-x_j|}
                              \frac{p_j}{p_i+p_j}
                          \le C\eps e^{-d_i}.
\]
Later indices have mass ratio at most $2^{-4R}$ and there
are at most two points at a given positive integer distance.
Write $\det' L$ for the determinant on $\sqrt p^\perp$.
The principal minor omitting the first coordinate is
$p_1\det' L$, by the unit null vector. By Hadamard's
inequality and $p_1\ge1/2$,
\[
             \prod_{i\ge2}(1-\lambda_i^2)
                 \le 2^{R+1}\prod_{i\ge2}(C\eps e^{-d_i}).
\]
Now $\sum_{i\ge2} d_i=R+aR/2$. Equation~\eqref{eq:envelope}
gives the required lower bound, and \eqref{eq:nolog} gives
the upper bound.
\end{proof}

\section{Controlling several small gaps together}\label{sec:delete}

What prevents the example of Proposition~\ref{prop:harmonic}
from occurring for ordinary Gaussian families? In that example
some components are identifiable even though their prior masses
are very small. In a family with controlled relative entropies,
two components that can each be recognized often enough cannot
have arbitrary prior odds. We use this constraint only after
discarding the components with low recognition probability.

In this section the finite family has pairwise positive affinities,
so the kernel of $L$ is exactly the span of $\sqrt p$ by the
difference formula. We set $\det' L=1$ for one label.
By \eqref{eq:coarse}, at full sample size
\begin{equation}\label{eq:Lcost}
        V\le C(\tr A-1)-\tfrac12\log\det' L
\end{equation}
for a uniform list. We work with the weighted form to handle
coarse groups.

\begin{lem}[Grouping]\label{lem:group}
Partition the labels into $b$ nonempty groups of diameter
at most $d_0$ in $\Delta$. Give each group its total prior
mass and the conditional mixture of the laws in that group.
Write $L_G$ for the resulting matrix $L$. Then
\[
        -\log\det' L\le -\log\det' L_G+
                         C_{d_0}(b+\tr A-1).
\]
\end{lem}
\begin{proof}
In $\sqrt p^\perp$ let $E$ consist of the vectors for which
$x_i/\sqrt{p_i}$ is constant within groups.
Let $F_0$ be the orthogonal complement there.
The compression of $L$ to $F_0$ is at least $c I$,
$c=e^{-d_0}$, by the proof of Lemma~\ref{lem:gap}.
The negative logarithm of its determinant costs at most
$C_c(\tr A-1)$ by $-\log(1-z)\ll_c z$ for $0\le z\le1-c$.
The compression to $E$ is $L_G$ on its nonconstant space by
\eqref{eq:condvar}. To compare with the Schur complement,
for $x\in E,y\in F_0$ put $a=\langle x+y,L(x+y)\rangle$.
The same conditioning gives $a\ge c\|y\|^2$, and
$\langle x,Lx\rangle\le2a+2\|y\|^2$ since $L\le I$.
Minimizing $a$ over $y$ shows that the Schur complement on
$E$ is at least $c/(2+2c)$ times the compression.
Taking determinants proves the claim.
\end{proof}

\begin{lem}[Deletion]\label{lem:delete}
Remove label $i$ and renormalize all remaining masses.
If $L_{-i}$ is the resulting matrix of the smaller experiment,
then
\begin{equation}\label{eq:delete}
             \det' L\ge \frac{L_{ii}}{1-p_i}\det' L_{-i}.
\end{equation}
\end{lem}
\begin{proof}
In \eqref{eq:condvar} reveal also whether $I=i$. The
contribution with $I\ne i$ is exactly the form of $L_{-i}$
on the other coordinates, as the normalization cancels.
Minimize the left side over the coordinate $x_i$.
Thus the Schur complement after eliminating $i$ dominates
$L_{-i}$. Take a principal minor omitting a second index
$j$. Its determinant before elimination is $p_j\det' L$.
After elimination it is $L_{ii}$ times the corresponding
minor of the Schur complement, at least
$L_{ii}p_j\det' L_{-i}/(1-p_i)$. This proves \eqref{eq:delete}.
\end{proof}

Iterate Lemma~\ref{lem:delete} on the group experiment as long
as some diagonal entry $L_{ii}\ge1/2$ is available.
The cost in negative log determinant is at most $b\log2$.
For the remaining labels write $P_i,p_i$ again for their laws
and current prior masses. Every remaining $A_{ii}$ exceeds
$1/2$. This diagonal entry is the mean under $P_i$ of the
posterior probability of label $i$. Consequently
\[
           P_i\{p_i\dd P_i\ge p_j\dd P_j/3\}\ge1/3 .
\]
Indeed the posterior is at least $1/4$ with probability at
least $1/3$. The displayed event has probability at most
$3p_i/p_j$ under $P_j$. The binary relative entropy inequality
on that event gives
\begin{equation}\label{eq:prior}
              \log^+(p_j/p_i)\ll1+\KL(P_i\|P_j),
\end{equation}
where $\log^+ x=\max(0,\log x)$. For example, an event of
probabilities $u,v$ gives $\KL\ge u\log(1/v)-\log 2$ by
Jensen on the event and its complement. Importantly, the
mass ratios in \eqref{eq:prior} remain unchanged under further
deletions.

Now delete $j$ while keeping $i$. Monotonicity of the posterior
probability of a label other than $j$, taken as a union, gives
\begin{equation}\label{eq:pivot}
       L_{jj}\ge\int\frac{p_i\dd P_i\,\dd P_j}
                              {p_i\dd P_i+p_j\dd P_j}
                \ge\frac{p_i}{p_i+p_j}e^{-\Delta(P_i,P_j)} .
\end{equation}
The second bound is Cauchy. Combining \eqref{eq:delete},
\eqref{eq:prior} and \eqref{eq:pivot}, and using
$\Delta(P_i,P_j)\le\KL(P_i\|P_j)$ by Jensen, the cost for
this deletion is at most $C(1+\KL(P_i\|P_j))$.
Consequently we can use \emph{any} rooted tree on the retained
labels. Delete leaves towards the root, paying relative entropy
from parent to child. We have proved
\begin{equation}\label{eq:treekl}
       -\log\det' L\ll_{d_0} b+\tr A-1+
                 \sum_{i\to j}\KL(P_i\|P_j)
\end{equation}
for the original experiment, where the edges refer to this last
tree of group laws. The tree can be chosen after the deletions
of low recognition probability. The direction of each divergence
will be useful for scale families.

\section{Sharp orders for Gaussian and Poisson families}\label{sec:families}

For a family $\calF$, let $V^*_{n,k}$ and $\tau^*_{n,k}$ be the
suprema of $V$ and $\tau$ over lists of length exactly $n$ from
$\calF$. We allow repetitions. In a Poisson model it is convenient
to measure length on the square root scale. In particular, the
interval $[0,r^2]$ of means has length $r$ on that scale.

\begin{thm}\label{th:fam}
Let $d\ge1$ be fixed, $r>0$, $2\le k\le n$, $t=k/n$, and set
\[
 J=\log\left(e+\frac n{n-k+r}\right).
\]
Consider either of the location families
\begin{align*}
 &\calN(\theta,I_d),\quad \|\theta\|\le r,\\
 &\bigotimes_{i=1}^d\Poi(\theta_i^2),\quad
             a_i\le\theta_i\le a_i+r,\quad a_i\ge0,
\end{align*}
or the scale family $\calN(0,e^{2\theta})$, $|\theta|\le r$.
In the Poisson model the coordinates are independent and the
offsets $a_i$ may vary with $n$.
For all these families, $V^*_{n,k}\asymp_d t^2r^4$ if $r\le1$.
For $r\ge1$,
\begin{equation}\label{eq:table}
 V^*_{n,k}\asymp_d t^2
 \begin{cases}
      \min\{n,r^2,r\sqrt J\}&\text{location, }d=1,\\
      \min\{n,r^d\}&\text{location, }d\ge2,\\
      \min\{n,r\}&\text{scale}.
 \end{cases}
\end{equation}
The same estimates hold with $V$ replaced by $I_k$ by
Theorem~\ref{th:entropy}. All comparisons are uniform in $a_i$.
For any sequence of parameters, $\tau^*_{n,k}\to0$ if and only
if $t^2B_*\to0$, and $\tau^*_{n,k}\to1$ if and only if
$t^2B_*\to\infty$, where
\[
 B_*=r^4\quad(r\le1),\qquad
 B_*=\min\{n,r^d\}\quad(r\ge1)
\]
with $d=1$ for scales.
\end{thm}

For full samples, Liang and Han \cite[Corollaries 1.6
and 1.8]{LH} give the one-dimensional location orders, taking
the supremum over all population sizes or over sizes at most $n$.
In the latter case their ranges extend up to $r=n^{0.99}$
for Gaussian means and $r^2=n^{1.99}$ for Poisson means starting at
zero. They allow any fixed exponents strictly below one and
two, respectively. The term $J$ keeps track of what happens
beyond those ranges
and when labels are missing. Their bounds for higher dimensional
Gaussian means leave logarithmic factors, including a factor
$\log r$ in dimension two. For Gaussian scales, Dewasurendra
\cite[Corollary 5 and Theorem 6]{Dew} gives the sharp envelope
over all sizes, and the transition in chi-square divergence
for marginal experiments when $1\le r\le c_0 n$.
Here all rates in \eqref{eq:table} hold for the logarithm
throughout the range, including above the transition.

\subsection{How large can the squared norm be?}

For Gaussian and Poisson locations the affinities at $\theta,\phi$
are respectively
$e^{-\|\theta-\phi\|^2/8}$ and $e^{-\|\theta-\phi\|^2/2}$.
For scales the affinity is $\cosh(\theta-\phi)^{-1/2}$.
These follow by completing a square or summing an exponential
series. We first show that
\begin{equation}\label{eq:Bfamily}
                       \sup_{\rm lists} F^2\asymp_d B_*.
\end{equation}

For an upper bound on $\tr A$ integrate the pointwise supremum
of the densities. Indeed the trace integrates a weighted average
with posterior weights. For $r\ge1$ this gives $O_d(r^d)$ for
locations and $O(r)$ for scales. For Gaussians, partition the
parameter set into unit cubes or intervals. The integral for one
piece is bounded by translation or rescaling and Gaussian decay.
For a Poisson coordinate, below and above the interval of means
the supremum mass at an integer $j$ is attained at an endpoint.
Within the interval it is $O((1+j)^{-1/2})$ by Stirling at
mean $j$. The sum is $O(1+r)$, and the envelopes multiply.
Now $F^2\le\tr A-1\le n-1$.

For $r$ sufficiently small we have $\tr A-1=O_d(r^2)$.
For Gaussian locations the pairwise chi-square divergence is
$e^{\|\theta-\phi\|^2}-1$. For scales $\sigma_1,\sigma_2$
in that order, one plus the divergence is
\[
           \frac{\sigma_2^2}
             {\sigma_1\sqrt{2\sigma_2^2-\sigma_1^2}}
                =1+O(r^2)
\]
for $|\log\sigma_i|\le r$ small. Use convexity in the reference
law. For Poisson coordinates with $a_i\ge r$, one plus the
divergence is $\exp((\theta_i^2-\phi_i^2)^2/\phi_i^2)=1+O(r^2)$.
In the other coordinates the means are at most $4r^2$, and
the integral of the envelope is $1+O(r^2)$, by summing
$(4r^2)^j/j!$ for $j\ge1$. For clarity when both types occur,
bound the trace integrand by the envelope on the latter
coordinates times the trace integrand for the former with
the prior updated by the latter observations. More explicitly,
if the densities are $u_i(x)v_i(y)$ and
$q_i(y)=p_i v_i(y)/\sum_jp_jv_j(y)$, then
\[
 \frac{\sum_i p_i u_i(x)^2 v_i(y)^2}{\sum_i p_i u_i(x)v_i(y)}
 \le \sup_i v_i(y)\,
       \frac{\sum_i q_i(y)u_i(x)^2}{\sum_i q_i(y)u_i(x)} .
\]
Zero denominators give zero contributions. The trace bound
for $u$ is uniform over priors, using the product formula for
one plus chi-square divergence. Thus $F^2\le(\tr A-1)^2\ll_d r^4$.
For the rest of $r\le1$ use the bound at one.

For the lower bound take two laws at distance $\min(r,1)$
in one coordinate, repeated with proportions $p,1-p$ between
$1/3$ and $2/3$. The nonconstant eigenvalue of the two-label
matrix is
\[
  p(1-p)\int\frac{(\dd P_1-\dd P_2)^2}{p\dd P_1+(1-p)\dd P_2}
           \gg 1-\int\sqrt{\dd P_1\dd P_2}
           \gg\min(r^2,1).
\]
This suffices when $B_*$ is bounded. Otherwise use a grid of
$m\asymp_d B_*$ points with $2\le m\le n$ and sufficiently large
constant spacing. Balance the multiplicities to within one.
In the weighted matrix of size $m$, each $1-A_{ii}$ is at most
the sum over $j\ne i$ of the pairwise affinities multiplied by
$\sqrt{p_j/p_i}\le\sqrt2$, by bounding each other posterior
probability by the square root of its odds against $i$.
The sum is at most $1/8$ by the grid spacing. Thus
$F^2\ge(\tr A-1)^2/(m-1)\gg m$. This proves \eqref{eq:Bfamily}.

By \eqref{eq:generalV} we now have the lower bound $ct^2 B_*$
with $c$ depending only on $d$, and the matching upper bound
for $t\le1/2$. Also $V\ll_d t^2B_*$ holds for $r\le1$,
by \eqref{eq:cap} and the bounded diameter (the number of
terms is at most $4\alpha$). In what follows take $r\ge1$,
$t>1/2$.

\subsection{When separate estimates for the gaps would lose a logarithm}

It suffices here to bound the cost at $k=n$, by projection.
The bound $V\le n$ is automatic, so consider the other term
in each minimum. For scales, partition the log scales into
intervals of length one. These have bounded diameter in
$\Delta$. On the retained groups of \eqref{eq:treekl} take
the chain in increasing order. For $x\le y$ the directed
relative entropy from log scale $x$ to log scale $y$ is
\[
                    y-x+(e^{2(x-y)}-1)/2\le y-x.
\]
By joint convexity, averaging independently over two groups
gives a cost bounded by one plus their center distance.
The sum is $O(r)$. Equations \eqref{eq:treekl} and
\eqref{eq:Lcost} give the result.

For Gaussian locations use unit cubes and a Euclidean minimum
spanning tree on the retained centers. A directed relative
entropy between groups is $O_d(1+\ell^2)$ for center distance
$\ell$, by the formula $\|\theta-\phi\|^2/2$ before mixing.
For $d\ge2$ we use
\begin{equation}\label{eq:mst}
                   \sum_{\rm edges}\ell^2
               \le \sum_{\rm edges}\ell^d\ll_d r^d .
\end{equation}
Here is a proof to include the case $d=2$. Centers have spacing
at least one. The open ball of diameter an edge contains no
other center by the cut property. The balls at the midpoints
of radii $\ell/10$ have bounded overlap. Indeed, if several
contain a point, write $H$ for their largest edge length.
All lengths are at least $H/2$, since otherwise an endpoint of
a shorter edge lies in the open diameter ball of the largest.
Contract tree edges of length $<H/2$. Centers in different
components are at distance at least $H/2$ by minimality.
All endpoints in question lie within $H$ of the point, so
packing bounds the number of components involved. The selected
edges between them form a forest. This proves bounded overlap,
and volume gives \eqref{eq:mst}. Hence $-\log\det' L\ll_d r^d$
by \eqref{eq:treekl}.

For Poisson locations, the same proof works on a cube of side
$h\ge1$ whose lower endpoint in every coordinate is at least
$h$. Indeed, for positive $x,y$ with $x\le2y$,
\[
   \KL(\Poi(x^2)\|\Poi(y^2))\le (x^2-y^2)^2/y^2\le9(x-y)^2
\]
by $\log u\le u-1$. This gives $-\log\det'L\ll_d h^d$
there, uniformly over finite priors. Near the boundary the
directed divergence can be infinite. The following decomposition
uses only affinities at the steps that approach this boundary.

If a cube of side $h$ contains a finite prior, partition it into
its $2^d$ half-sized subcubes, assigning shared faces consistently.
For each nonempty child $B'$ take the law of labels conditioned
to lie in $B'$ and denote the new matrix by $L_{B'}$.
By \eqref{eq:condvar}, $L\ge\bigoplus_{B'}L_{B'}$.
All the nonzero eigenvalues of the direct sum can be matched
with larger or equal eigenvalues of $L$ by minimax. At most
$2^d-1$ positive eigenvalues remain unmatched. Each is at least
$e^{-d h^2}$ by Lemma~\ref{lem:gap}. Thus
\[
         -\log\det'L\le 2^d d h^2+
                         \sum_{B'}(-\log\det'L_{B'}).
\]
Start at side $r$ and subdivide only cubes failing the lower
endpoint condition, stopping also if $h<1$. At this last size
the bounded diameter and the trace bound give cost $O_d(1)$
by Lemma~\ref{lem:group} with one group. At level $j$ only
$O_d(2^{(d-1)j})$ cubes can need subdivision, as they lie along
one of the lower faces. Charging the subdivision and all
children that stop to their parent costs at most
$O_d((r/2^j)^d)$ per parent since $d\ge2$.
Summing the geometric series proves $-\log\det'L\ll_d r^d$.
Equation~\eqref{eq:Lcost} concludes the proof in these dimensions.

\subsection{One-dimensional locations and the missing labels}

For both models $D_j\ll r^2/j^2$ by equal intervals.
In \eqref{eq:cap} we have $\alpha\ll r$, giving bounds
$O(r^2)$ and, as before, $O(n)$. Assume $r<n$.
The joint logarithmic cutoff in that equation is at most
\[
                         \log\frac{C n}{n-k+1+\alpha}.
\]
When $\alpha\ge r/\sqrt J$ this is $O(J)$, and
$\sum_{j\ge1}\min(r^2/j^2,J)\ll r\sqrt J$ by splitting
at $r/\sqrt J$. Otherwise the function
$x\log(Cn/(n-k+1+x))$ is increasing for $0<x\le n$
with $C$ sufficiently large. Use $q\le4\alpha$ and evaluate
at $x=r/\sqrt J$ for the same bound.

The lower bound from \eqref{eq:Bfamily} suffices if $r\ge n$
or $H=\min(r^2,J)$ is bounded. Otherwise choose
$m\asymp r/\sqrt H$ points with $2\le m\le n$, spaced by at
least $c\sqrt H$, using a sufficiently small absolute $c>0$.
Again balance multiplicities to within one. On each observation
predict the parameter by maximum likelihood, breaking ties
by index. The probability under one parameter of choosing a
specified other parameter is bounded by the corresponding
affinity. Thus the error under any parameter and the sum of
the error probabilities \emph{into} any parameter are both
at most
\[
                         \epsilon=C e^{-c_0 H}
\]
for absolute $C,c_0>0$. In particular the prediction probabilities
$w_j$ under $Q$ are comparable to $1/m$ for $H$ sufficiently large.

Let $X$ count the predictions in each category. Under either law
$\EE X=kw$. Under $P_{n,k}$,
\[
                          \EE\|X-kw\|^2\le2k\epsilon+n-k .
\]
Indeed, conditional on the true labels the trace of the covariance
costs at most two per expected error, by comparison with the true
category vectors. The conditional mean is the sum of all $n$
prediction probability vectors minus the sum over $n-k$ omitted
labels. The latter sum has trace of covariance at most $n-k$,
by the finite population variance formula and the unit bound
on each norm. Thus a ball about $kw$ of radius
$R=C\sqrt{k\epsilon+n-k}$ has probability at least $1/2$.

Under $Q_{n,k}$, $X$ is multinomial with largest atom at most
$(C\sqrt{m/k})^{m-1}$. To see this, condition independent
Poisson variables with means $kw_j$ on having sum $k$.
Use Stirling for each largest mass and for the conditioning
probability, absorbing a factor $\sqrt m$ into $C^{m-1}$.
The ball contains at most $(C(1+R/\sqrt m))^{m-1}$ integer
points of sum $k$. Project onto the first $m-1$ coordinates,
add disjoint unit cubes, and bound the volume of the enlarged
ball by the ball volume formula. Hence its independent probability
is at most
\[
 \left(C\sqrt{\epsilon+(n-k+m)/n}\right)^{m-1}
                        \le \exp(-c_1(m-1)H),
\]
since $k>n/2$ and $(n-k+r)/n\ll e^{-H}$ for large $H$.
Cauchy on this event yields $V\gg (m-1)H\gg r\sqrt H$.
This is the required lower bound.

Finally \eqref{eq:Bfamily} and Theorem~\ref{th:testing} give the
criterion at zero for the supremum in total variation, and
sufficiency at one. When $t^2B_*$ is bounded, \eqref{eq:table}
and the small-range estimate give bounded $V^*_{n,k}$.
Indeed either $t\le1/2$ or $B_*$ is bounded. Thus no such
subsequence has $\tau^*_{n,k}\to1$, proving necessity as well.

\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, searched the
literature and wrote and reviewed the manuscript.
Lean 4 with Mathlib checked finite statements on degrees,
edge deletion, the cubic row bound, the derivative count
at traces, Maclaurin's product inequality and powers of
finite Gram kernels. Exact calculations in Python tested small permanents,
the polynomial recurrence against Wick pairings, and formulas
for samples, pair statistics and deletion of a label. Further
checks used exact product integrals and determinants and
numerical logarithms for entropy. The analytic and asymptotic
results rely on the written proofs. No independent review is claimed.

\phantomsection

\end{document}